\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=.92in,vmargin=.85in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{xcolor}
\definecolor{cblue}{RGB}{24,90,175}
\definecolor{cred}{RGB}{185,38,38}
\definecolor{cgray}{RGB}{95,95,95}
\definecolor{cgold}{RGB}{175,115,0}
\definecolor{cbg}{RGB}{245,248,253}
\definecolor{cbgred}{RGB}{253,245,245}
\usepackage[hidelinks,unicode]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newcommand{\E}{\mathbb E}
\newcommand{\Prb}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\dd}{\mathrm d}
\newcommand{\ex}{\operatorname{ex}}

\newcommand{\term}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\hypersetup{pdftitle={A 26-label counterexample and improved lower bounds for the Turán densities of 3-graph cliques},
pdfauthor={Matthew Teschke}}
\title{A $26$-label counterexample and improved lower bounds for the Tur\'an densities of $3$-graph cliques}
\author{Matthew Teschke}
\date{December 2026}
\begin{document}
\maketitle

\begin{abstract}
Tur\'an conjectured that the limiting maximum edge densities of
$3$-graphs avoiding $K_5^{(3)}$ and $K_6^{(3)}$ are $3/4$ and $21/25$,
respectively. Ma and Zhao recently disproved both predictions.
The standard construction $F(R)$ keeps triples seeing both colours
in a balanced red--blue pair colouring and has density $3/4$.
We change the link of one exceptional class over a weighted six-cycle.
To prevent a fifth vertex from extending an old four-clique, the
missing link pairs must meet every such clique.
On the core this costs $14$ in ordered pair weight, below the
break-even cost $15$. The difference gives a gain linear in the
mass of the exceptional class.

We obtain an explicit deterministic $K_5^{(3)}$-free pattern on
$26$ weighted labels of density above $3/4$, verified in Lean~4.
A standalone sign-matrix inequality proves that $26$ is minimal
under stated restrictions on the core and exterior. Refinements give
\[
 \pi(K_5^{(3)})>3/4+3.8589895533\cdot10^{-12},\qquad
 \pi(K_6^{(3)})>21/25+3.7288631\cdot10^{-14}.
\]
A three-destination rule for omissions lets us keep five-cliques
inside one slot while preventing six-cliques. We also give a family
of density $3/4$ outside $F(R)$. Its alternating six-cycle has exact
ordered edit distance $7/96$ from $F(R)$. No $K_5^{(3)}$-free extension
by unsplit independent classes improves its density for one insertion
after arbitrary finite subdivision or two insertions without subdivision.
\end{abstract}

\section{Introduction and main results}\label{intro}
Write $K_k=K_k^{(3)}$ and $\pi_k=\lim_{n\to\infty}\ex(n,K_k)/\binom n3$,
where $\ex(n,K_k)$ is the maximum number of edges in a $K_k$-free $3$-graph on $n$ vertices.
Averaging over induced subgraphs makes the ratios nonincreasing.
Following his graph theorem in 1941, Tur\'an posed the hypergraph problem
and conjectured the value $1-4/(k-1)^2$ for $k\ge4$
\cite{T41,T61,T70}. Sidorenko disproved the corresponding conjecture in
higher uniformities \cite{S81,S95}. See also Keevash \cite{Keevash}.
Ma and Zhao \cite[Theorem~1.1]{MZ} proved $\pi_k>1-4/(k-1)^2$ for every $k\ge5$.
Their argument leaves $k=4$ open.

\term{Intuition for the $14<15$ mechanism}
Given a red--blue pair colouring $R$, let $F(R)$ keep the triples
seeing both colours. For total mass $N$, write $E$ for the sum,
weighted by vertex mass, of squared red-degree deviations from $N/2$.
Goodman's identity gives limiting density $3/4-3E/N^3$. Balanced
degrees attain $3/4$, so recolouring alone cannot improve it.

Ma and Zhao add a complete tripartite $3$-graph inside a red clique.
We change which pairs form triples with a vertex of one exceptional
class $T$. To block a five-clique through that vertex we must omit a
pair from each old four-clique. Our six-cycle has mass $8$ and blue
degree $3$ throughout. Opening the link to all core pairs gains
$8\cdot3=24$ units of ordered pair weight. The degree imbalance at
$T$ costs $3^2=9$ to first order, leaving $15$ for omissions.
Five pair types suffice and cost $14$, so the gain stays positive
for small positive mass of $T$. An exterior matching spreads the
remaining degree errors over many labels, driving their squared
loss $E_{\rm out}$ to zero.

The issue for a finite pattern is how few labels suffice. Indeed, from
any sufficiently large example of density $3/4+\eta$ with fixed
$\eta>0$, one can take a label per vertex and omit all repeated types.
The resulting blow-up has limiting density
$(3/4+\eta)(1-1/n)(1-2/n)$. We give an explicit deterministic
$(D,\mathcal T)$ pattern on just $26$ labels. A sign-matrix lemma with
constant $298$ gives a matching lower bound in a specified model
without enumeration. An exact finite calculation improves the constant
to $269$ and widens the range of the result.

For $K_6$ we change where selected pairs may extend. We can then add
monochromatic triples that complete five-cliques inside the core
while blocking every sixth vertex. Finally we ask which examples
at equality admit a profitable change of link. A family outside $F(R)$ reaches
$3/4$, yet its six-label member resists both a single insertion and two
simultaneous insertions under the hypotheses of Theorem~\ref{equal}.

\begin{proposition}[Scaling]\label{scale}
If $\pi_5\ge3/4+\delta_5$, then
\[
 c^*:=\lim_{k\to\infty}(k-1)^2(1-\pi_k)
 =\inf_{t\ge2}t^2(1-\pi_{t+1})\in[2,4-16\delta_5].
\]
\end{proposition}
\begin{proof}
For $t\ge2$, de Caen's bound \cite{Caen} gives $1-\pi_{t+1}\ge1/\binom t2$.
Indeed let $p_j$ be the probability that $j$ independent uniform vertices
are distinct and form a clique, allowing coincidences for $j=2$ so $p_2=1$.
Given a $j$-clique, count its $(j-1)$-faces extended to a $j$-clique by a fresh
draw. Unless the whole clique extends, at most two faces extend, since
a missing triple through the draw spoils every face containing its old pair
(and a collision allows at most one). Counting by the shared face and
writing $U$ for the probability of extending a random $(j-1)$-tuple
(zero off cliques), we have $\E U=p_j$. Thus for $j\ge3$,
$j p_j^2/p_{j-1}\le j\E U^2\le 2p_j+(j-2)p_{j+1}$ by Cauchy--Schwarz
and the face count. For $p_j>0$ this bounds $1-p_{j+1}/p_j$ by
$j/(j-2)$ times $1-p_j/p_{j-1}$, hence by $\binom j2(1-p_3)$.
At the first zero the left side is one. Taking limits gives the claim.

For the Fekete argument put $f(t)=(1-\pi_{t+1})^{-1/2}$. Join two asymptotically extremal
examples of clique capacities $s,t$ by including all crossing triples.
Capacities add. The limiting missing fraction at proportions $x,1-x$ is
$x^3/f(s)^2+(1-x)^3/f(t)^2$, minimized by H\"older at
$x=f(s)/(f(s)+f(t))$. Thus $f(s+t)\ge f(s)+f(t)$.
Writing $n=qt+r$ with $2\le r\le t+1$ gives
$\liminf f(n)/n\ge f(t)/t$, hence the limit equals the supremum.
Take inverse squares and use $t=4$.
\end{proof}

\begin{theorem}\label{bounds}\normalfont
We have $\pi_5\ge3/4+\delta_5$, $\pi_6\ge21/25+\delta_6$, where
\begin{align*}
\delta_5&=\frac{43670576221782906453459758609438249}
{11316583167293870238962594676087915235469273088}
>3.8589895533\cdot10^{-12},\\
\delta_6&=\frac{6385899251464286271003160466735163367140203}
{171255930469427169175302747524352070401417829933946560125}
>3.7288631\cdot10^{-14}.
\end{align*}
In particular
\[
 c^*\le4-\frac{43670576221782906453459758609438249}
 {707286447955866889935162167255494702216829568}
 <4-6.1743832853\cdot10^{-11}.
\]
\end{theorem}

\term{Comparison with Ma and Zhao}
The first three rows give rounded excesses over the conjectured
densities. Each of the last two rows divides the third row by the
indicated benchmark. Neither benchmark optimizes the full construction
of Ma and Zhao.
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
 & $\pi_5-3/4$ & $\pi_6-21/25$\\
\midrule
Ma--Zhao v1, displayed family, optimized & $5.037\cdot10^{-22}$ & $3.223\cdot10^{-23}$\\
Ma--Zhao, reweighted $13$ classes & $8.013\cdot10^{-19}$ & $5.041\cdot10^{-21}$\\
Theorem~\ref{bounds} & $3.859\cdot10^{-12}$ & $3.729\cdot10^{-14}$\\
\midrule
Ratio to displayed family & $7.66\cdot10^9$ & $1.16\cdot10^9$\\
Ratio to reweighted examples & $4.82\cdot10^6$ & $7.40\cdot10^6$\\
\bottomrule
\end{tabular}
\end{center}
The displayed excesses in \cite[(3) and Section~3]{MZ} are $M(x)$
and $8M(x)/125$, where
\[
 M(x)=162x^3-\frac{3(59128)^2x^4}{2(1-632x)}.
\]
The adjusted red probability on $QS$ is $1/2-389x/(1-632x)$.
On $0<x<1/1410$ the probabilities are admissible and $M'(x)/x^2$
decreases through zero, since $x(4-1896x)/(1-632x)^2$ increases.
Bisection with rational endpoints brackets both maxima.

For the second row, use the notation of \cite[Sections~2--3]{MZ}.
Take $(r,x)=(0,1/3700000)$ for $K_5$ and $(76,1/8000000)$ for $K_6$.
Set $d=76(161+r)x^2$. Use weights
\[
\begin{aligned}
 w(X_i)&=3x,\quad w(Y_1)=y=1/2-79x,\quad
 (w(U_j),w(V_j),w(Z_j))=(15,29,35)x\quad(j=2,3),\\
 w(P)&=rx,\qquad w(Q)=q=76x+d,\qquad w(S)=s=1/2-(164+r)x-d.
\end{aligned}
\]
Take $QS$ blue, $Y_1Q$ blue with probability $f=((161+r)x+d)/y$
and $U_jZ_j$ red with probability $3/5$, independently on free pairs.
The remaining colours are prescribed. These choices are allowed by
\cite[Lemmas~2.1 and~3.1]{MZ}, including the empty $P$ for $K_5$.
Only $Y_1,S$ have nonzero red-degree errors on occupied classes,
respectively $d-qf,-d$. Thus the five-clique excess is
\[
 D=162x^3-3\big[y(d-qf)^2+sd^2\big].
\]
For $r=76$ the mass of $X_1\cup Y_1\cup P$ is $1/2$, so the two
modified slots are balanced and the six-clique excess is $(2/5)^3D$.
The factor is the probability that all three vertices lie in these
slots. Exchanging destinations of equal mass has zero net cost.
Section~\ref{six} gives a separate comparison with a two-destination
lift at fixed core masses.

\term{Finite patterns}
A \emph{capacity-two pattern} on labels of positive masses $w_i$ omits
$iii$, omits $iij$ for arrows $ij\in D$, and omits the distinct triples
in $\mathcal T$. All other types are present. Repetitions mean different
vertices of the same label. Write $N=\sum w_i$ and $P$ for the sum of
$w_iw_jw_k$ over missing ordered triples, including repetitions. A pattern
is free if every multiset of the forbidden size has a missing subtriple.
Replacing labels by independent sets in the indicated proportions then
gives free graphs of limiting density $1-P/N^3$. Indeed rounding changes
the proportions by $o(1)$ and sampling the same physical vertex twice has
probability $o(1)$.

\begin{theorem}\label{small}\normalfont
There are $K_5$-free $(D,\mathcal T)$ patterns on $26$ labels with
$(N,N^3-4P)=(260929,9321)$ and $(432735,252291)$.
The first has $269$ arrows and $840$ missing distinct triples.
Their excesses over $3/4$ exceed $1.3117\cdot10^{-13}$ and
$7.7835\cdot10^{-13}$. With all masses one there are examples with
$(N,N^3-4P)=(143693,9)$ and $(143963,15)$.
\end{theorem}

Lean~4 verifies the first pattern and the strict bound
$\ex(n,K_5)/\binom n3>3/4+9321/(4\cdot260929^3)$ for every $n\ge3$.
Together with a separate six-clique witness, it verifies a fixed
improvement for each $k\ge5$ for all sufficiently large $n$
(Section~\ref{verification}).

\begin{theorem}\label{transport}\normalfont
Consider a $K_5$-free pattern of Section~\ref{five} with one exceptional
label, positive excess, $A>0$, $0<q\le2A$ and $G/A^3\le0.0083$.
The exterior may have unequal degree errors, rectangular incidence
matrices and either colour on each $Q$ loop.
\begin{itemize}
\setlength{\itemsep}{0pt}
\item If $h/A\ge8/3$, the augmented sign matrix $W$ of Section~\ref{sign}
has rank at least ten. With exactly six occupied core labels the
minimum number of occupied labels is $26$. The analytic proof uses
constant $298$. With the computer-assisted refinement to $269$, both
conclusions hold already for $h/A\ge2.44$.
\item If $h/A\ge2.68$, the excess is less than $4.029026549\cdot10^{-12}$.
\item If $h/A\ge2.678$ and all occupied label masses are positive integers
(in particular $t_0\ge1$ in original units), their sum is at least $141375$.
\end{itemize}
\end{theorem}
\term{Scope of the cutoffs}
The bounds on $G/A^3$ and $h/A$ isolate the problem of transporting
degree errors through the exterior of the blue six-cycle and its
refinements. The limiting example has $G/A^3\approx0.00823$ and
$h/A\approx2.683$, so the ceiling leaves less than $4.41\%$ above
$\delta_5$ in the specified range. This comparison gives no global
optimum over cores or upper bound on $\pi_5$.

The integer bound concerns total mass before splitting, which becomes
the number of unit labels after splitting. The smaller unit example
is within $1.65\%$ of this bound.

Ordered edit distance is the limiting probability of disagreement on
a uniform ordered triple. In the next two statements, the link of
a new label consists of the old pairs that make an edge with it.
Its double neighbours are the old vertices that make an edge with
two vertices of that label.
\begin{theorem}\label{equal}\normalfont
The alternating bijections of Section~\ref{family} give $K_5$-free
patterns on $2k$ labels for $k\ge3$ with maximum density $3/4$ over
all weights, attained at equal weights. For the alternating six-cycle
the minimum ordered distance to $F(R)$ is $7/96$, attained even with
$F(R)$ free. Consider $K_5$-free extensions of this equal-weight
six-label base. For a single insertion, subdivide the old labels
arbitrarily into finitely many types. For two insertions keep the old
labels unsplit. Each inserted class remains a single unsplit independent
label with one link and one double-neighbour set. The triple predicate
depends only on labels and the old triples are unchanged. The maximum
single link density is $3/4$. Neither insertion can raise the density.
\end{theorem}

\begin{theorem}\label{barriers}\normalfont
In a $K_5$-free pattern of Section~\ref{five} with $y>0$ and
$0<q\le2A$, suppose the core has mass one, common blue degree $A>0$
and no deletions. Then the linear coefficient $g$ of $G$ satisfies $g\le5A^2/4$,
and $G\le100A^3/243$. Positive gain forces $t<A$, and positive excess
in the exterior model is $O(A^6)$ as $A\to0$.

For $K_6$-free extensions of the balanced directed five-cycle,
subdivide the old labels arbitrarily into finitely many types, preserving
the old triples. The inserted class remains a single unsplit independent
label of positive mass with one link and one double-neighbour set, and the
triple predicate depends only on labels. The density is strictly below
$21/25$.

For $K_{t+1}$-free patterns on $t$ equal slots with whole destinations as in
Section~\ref{obstructions}, the sharp limiting bound is $1-4/t^2$.
The independent first-moment test there also cannot beat the constant four.
\end{theorem}

\term{Organization of the paper}
Section~\ref{five} builds the counterexample and refines its core for
the five-clique bound. Section~\ref{six} adapts the construction to
six-cliques. Section~\ref{sign} proves conditional minimality and
bounds the gain available from the exterior. Section~\ref{family}
explains why a different pattern of density $3/4$ outside $F(R)$
resists the same link perturbation. Section~\ref{obstructions} gives
structural obstructions and open problems. Section~\ref{verification}
describes the standalone exact verifier and the Lean~4 formalization.

\section{A core and one exceptional link}\label{five}
The six blocks of the small core $X$ supply a positive gain $G$ when
we edit the link of a single exceptional class $T$.
Two large reservoirs $Y,S$ form a bipartition with red pairs inside
each side and blue pairs between them. A small buffer $Q$ meets the
reservoirs in carefully chosen pairs to offset the imbalance from the
core at vanishing quadratic cost. We first count the gain and compress
the exterior to prove Theorem~\ref{small}, then refine the core by
nested prefixes for the five-clique bound in Theorem~\ref{bounds}.
Figure~\ref{fig:core} shows the two scales of the construction.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(158,73)
\small
\put(36,70){\makebox(0,0){\textbf{(a) The six-block core $X$}}}%
\put(116,70){\makebox(0,0){\textbf{(b) The exterior and the core}}}%
\put(72,1){\color{cgray!35}\line(0,1){71}}%
% Radius 21, centre (36,37). The red arc separates 24 from the blue edge.
{\color{cblue}\linethickness{1.2pt}%
\qbezier(39.8,55.8)(45.45,52.55)(51.1,49.3)
\qbezier(54.2,44)(54.2,37)(54.2,30)
\qbezier(51.1,24.7)(45.1,21.25)(39.1,17.8)
\qbezier(32.9,17.8)(27.25,21.05)(21.6,24.3)
\qbezier(17.8,30.9)(17.8,37)(17.8,43.1)
\qbezier(21.6,49.7)(27,52.75)(32.2,55.8)
\qbezier(14,49.7)(4,54)(4,47.5)
\qbezier(4,47.5)(4,41)(14,45.3)
\qbezier(14,28.7)(4,33)(4,26.5)
\qbezier(4,26.5)(4,20)(14,24.3)}%
{\color{cred}\linethickness{1pt}%
\multiput(33.8,54.2)(-1.41,-2.44){10}{\qbezier(0,0)(-.55,-.95)(-1.1,-1.9)}%
\multiput(34.2,19.1)(-1.45,2.51){10}{\qbezier(0,0)(-.55,.95)(-1.1,1.9)}%
\qbezier[18](52,44.6)(44,37)(52,29.4)
\qbezier[14](39.8,60.2)(50,64)(50,59)
\qbezier[14](50,59)(50,54)(40.3,57.3)
\qbezier[14](39.1,13.9)(50,10)(50,15)
\qbezier[14](50,15)(50,20)(39.5,16.7)}%
\put(36,58){\circle{7}\circle{8.5}\makebox(0,0){$0$}}%
\put(54.2,47.5){\circle{7}\makebox(0,0){$4$}}%
\put(54.2,26.5){\circle{7}\makebox(0,0){$2$}}%
\put(36,16){\circle{7}\makebox(0,0){$1$}}%
\put(17.8,26.5){\circle{7}\circle{8.5}\makebox(0,0){$5$}}%
\put(17.8,47.5){\circle{7}\circle{8.5}\makebox(0,0){$3$}}%
{\color{cgray}\footnotesize
\put(27.5,58){\makebox(0,0){$(1)$}}%
\put(62,47.5){\makebox(0,0){$(2)$}}%
\put(62,26.5){\makebox(0,0){$(2)$}}%
\put(27.5,16){\makebox(0,0){$(1)$}}%
\put(17.8,18.5){\makebox(0,0){$(1)$}}%
\put(17.8,55.5){\makebox(0,0){$(1)$}}}%
% Reservoirs above X and T. The two outer dotted arcs end at Q.
{\color{cblue}\linethickness{1.2pt}%
\qbezier(98.5,58)(116,58)(133.5,58)
\qbezier(91,52.5)(94.5,46.5)(98,40.5)
\qbezier(141,52.5)(137.5,46.5)(134,40.5)
\qbezier(113.5,35)(116,35)(118.5,35)
\qbezier(127,29.5)(123.5,24)(120,18.5)}%
{\color{cred}\linethickness{1pt}%
\multiput(96,53.2)(3.2,-1.715){8}{\qbezier(0,0)(1.25,-.67)(2.5,-1.34)}%
\multiput(136,53.2)(-3.2,-1.715){8}{\qbezier(0,0)(-1.25,-.67)(-2.5,-1.34)}%
\multiput(105,29.5)(1.48,-2.32){5}{\qbezier(0,0)(.56,-.88)(1.12,-1.76)}}%
{\color{cgray}\linethickness{1.3pt}%
\qbezier[28](81,52.5)(73,18)(103,13)
\qbezier[28](151,52.5)(159,18)(129,13)}%
\footnotesize
\put(87,58){\oval(22,11)\makebox(0,0){\shortstack{$Y$\\Red clique}}}%
\put(145,58){\oval(22,11)\makebox(0,0){\shortstack{$S$\\Red clique}}}%
\put(102,35){\oval(22,11)\makebox(0,0){\shortstack{$X$\\Core, $G>0$}}}%
\put(130,35){\oval(22,11)\makebox(0,0){\shortstack{$T$\\Exceptional}}}%
\put(116,13){\oval(26,11)\makebox(0,0){\shortstack{$Q$\\Balancing buffer}}}%
\put(36,3){\makebox(0,0){\textcolor{cblue}{Blue pairs}\quad
 \textcolor{cred}{Omissions $K$}\quad Rings $D_2$}}%
\put(116,3){\makebox(0,0){\textcolor{cblue}{Blue}\quad
 \textcolor{cred}{Red}\quad\textcolor{cgray}{Dotted links balance degrees}}}%
\end{picture}
\caption{Numbers in parentheses give block weights. In (a) the red
marks show the five omissions $00,11,05,13,24$ in the link of $T$.
In particular $24$ is blue in the core but omitted in the link.
Panel (b) shows the pair colours before the link edits.}
\label{fig:core}
\end{figure}

Use a core $X$ of masses $V_i$ and total mass $z$,
one exceptional class $T$ of mass $t$, and families $Y,S,Q$ of total
masses $y,s,q$. Write $Q_j$ also for the individual masses. Set
\[
 A=N/2-y-t,\qquad h=z-t,\qquad B=2A-q,\qquad y-s=h-B.
\]
Colour pairs symmetrically, including loops. Both $Y$ and $S$ are red
cliques, with blue pairs between them. The core is blue to $Y$ and red
to $S,Q$. The red neighbours of $T$ are precisely $Y$. Distinct $Q$ classes have red
cross pairs. Their loops and the $YQ,SQ$ incidences are arbitrary.

Start with $F(R)$. On $TXX$ retain precisely the pairs outside a symmetric
omission matrix $K$, and add $TTX_i$ for $i\in D_2$. Allow deletions
of core edges of ordered mass $3L_0$ (zero in our examples). Write $d_i$
for the blue degree within $X$, and $m_D=\sum_{i\in D_2}V_i$.

\begin{lemma}[Goodman excess formula for one exceptional link]\label{lem:profit}
Let $r_i$ denote the red degrees on all labels. Write
$E=\sum w_i(r_i-N/2)^2$ and let $E_{\rm out}$ be its part on $Y,S,Q$.
If $3J$ is the change in ordered edge mass from $F(R)$ and $G$ is
what remains of $J$ after the degree losses on $X,T$, then the
density excess $\delta$ over $3/4$ satisfies
\begin{equation}\label{profit}
\begin{aligned}
 J&=t\left(\sum V_i d_i-V^\top K V\right)+t^2m_D-L_0,\\
 G&=J-t(A+t)^2-\sum V_i(A-d_i)^2,\\
 \delta&=3(J-E)/N^3=3(G-E_{\rm out})/N^3 .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Each mixed triple has two positions incident with unlike colours.
At a fixed position of label $i$ the other two positions can supply
a red and a blue neighbour in either order. Summing over the three
positions and dividing by two gives Goodman's count \cite{Goodman}
for the reference edge mass,
\[
 3\sum w_i r_i(N-r_i)=3N^3/4-3E.
\]
The reference $TXX$ contains exactly the red pairs. Replacing them
by all pairs outside $K$ gains the blue pair mass less the omission
cost, for each of the three positions of $T$. The reference $TTX$
is empty, so the double neighbours contribute $3t^2m_D$.
Subtracting the core deletions $3L_0$ gives the first line.
The red errors $r_i-N/2$ are $A-d_i$ on $X$ and $-(A+t)$ on $T$.
Removing their squared contributions leaves exactly $E_{\rm out}$
to charge against $G$.
\end{proof}

\begin{remark}
Positive excess rules out any representation by $F(R)$ alone, even
allowing arbitrary pair colours within the classes.
\end{remark}

\term{The six blocks}
We apply Lemma~\ref{lem:profit} with $L_0=0$.
In order $0,\ldots,5$ use blue cycle $(0,4,2,1,5,3)$ and blue loops
$3,5$. The unordered omissions are $00,11,05,13,24$ and
$D_2=\{0,3,5\}$. With $V=(1,1,2,1,2,1)$ every blue degree is $3$.
At $A=3$ the ordered omission cost is $1+1+2+2+8=14<15=A(z-A)$,
so $G=t-3t^2-t^3$. In particular the linear coefficient is the
saving $15-14$, since $\sum V_i d_i-A^2=A(z-A)$.

\term{A worked example}
Scale to $V=(6,6,12,6,12,6)$ and put $t=1$, $z=48$, $A=q=18$, $h=47$.
All six blue degrees are $18$ and the cost is $504$. Thus
$G=(48\cdot18-504)+18-19^2=17$.
Match $m$ pairs $Y_i,Q_i$ of respective masses $47,18/m$, with only
the matching blue across $YQ$, blue $Q$ loops, all $SQ$ blue and
$S$ of mass $47m-29$. Then
\[
 E_{\rm out}=(47m+18)(18/m)^2,\qquad N=94m+38,\qquad
 \delta\big|_{m=1200}=\frac{23487}{2612182106299040000}>0.
\]
Indeed the absolute errors on $Y,Q$ are $18/m$ and the error on $S$
is zero. The loss tends to zero while $G$ stays fixed.
Here $h/A=47/18<8/3$, unlike the compact patterns below.

\term{Compression}
The matching uses many labels to keep every error small. Instead we
use nine $Q$ labels and ten rows in $Y,S$ combined, choosing different
subsets of $Q$ on different rows. Keep the six blocks unsplit and the
$Q$ loops blue. In the following data $(r,v)$ denotes
a row of mass $v$ with blue neighbours given by the set bits of $r$,
starting with the low bit for $Q_0$. Each line of pairs lists all rows
of one side.
\begin{center}\small
\begin{tabular}{@{}cl@{}}
\toprule
 & $N=260929$\\
\midrule
$V,t$ & $(64,61,139,79,143,81),\ 29$\\
$Y$ & $(458,21456),(6,1864),(104,30430),(416,11639),(284,27264),(145,37582)$\\
$S$ & $(327,41504),(246,37022),(173,22726),(315,28555)$\\
$Q$ & $(68,35,56,4,13,63,24,10,18)$\\
\midrule
 & $N=432735$\\
\midrule
$V,t$ & $(81,76,174,98,179,102),\ 37$\\
$Y$ & $(385,36998),(270,66303),(368,23250),(85,58553),(41,30976)$\\
$S$ & $(359,25879),(236,55147),(475,53495),(178,70606),(317,10390)$\\
$Q$ & $(40,48,58,19,36,82,7,85,16)$\\
\bottomrule
\end{tabular}
\end{center}
For the first pattern $A=401/2$, $B=110$, $h=538$, $G=65860$ and
every exterior error has magnitude $1/2$. Thus $4E_{\rm out}=260333$,
giving excess $9321/(4\cdot260929^3)$. The second gives
$84097/108045032598220500$. These counts use all triples of labels,
so neither construction requires random pair choices.

\term{Unit labels}
Use the following totals and prefix lengths.
\begin{center}\small
\begin{tabular}{@{}rllr@{}}
\toprule
$N$ & Block totals & Prefix lengths & Short rows\\
\midrule
143693 & $53,48,113,64,118,66$ & $59,58,4,3,2,1$ & 9\\
143963 & $52,48,114,65,118,66$ & $57,56,3,2,1$ & 38\\
\bottomrule
\end{tabular}
\end{center}
Make the first units of $2,3$ blue to each other. In block $4$ each
successive unit sees the indicated blue prefix of $5$, with all further
lengths zero. Make the first two units of $4$ red to $0$. Inherit all
other data. Use the matching of the worked example with $t=24$, $m=164$, $Q_i=1$,
$w(Y_i)=h-1$ reduced by one on the indicated initial rows, and
$s=y+163-h$. Here $A=163.5$ and $h=438,439$, respectively.
Both ratios $h/A$ exceed $2.678$ and only the second exceeds $2.68$.
Counting gives $(4G,4E_{\rm out})=(143282,143279),(143785,143780)$.
Splitting a parent of mass $w$ into $w$ unit labels and pulling back
the entire predicate preserves both the ordered count and freeness.
Every parent triple has exactly the product of its weights as its number
of lifts, also when parents coincide.

\begin{lemma}[$K_5$-freeness of nested-prefix refinements]\label{lem:k5free}
The six-block seed remains $K_5$-free under the following refinements.
Keep $K,D_2$ constant on the original blocks. Allow nested blue
neighbourhoods across $23$ and $45$ (ordered by inclusion on each side),
and let the colour of $04$ depend only on the vertex in $4$.
Keep all other core colours. The exterior incidences and $Q$ loops
may vary as in the model.
\end{lemma}
\begin{proof}
Positions always represent distinct vertices,
even when their labels agree.

Suppose a five-clique exists. All its $QQ$ pairs are red. A blue pair
would have a common label and could not occur with $T$, since $TQQ$
would be blue. The other three vertices would each see both endpoints
in red, forcing all three of their mutual pairs blue, a contradiction.

\emph{No vertex in $T$.}
Every triple is mixed. Three neighbours of one colour would form a
triangle in the other, so both colour graphs are induced five-cycles
\cite[Proposition~1]{BHS}. In such a cycle any two vertices have
incomparable neighbourhoods on the other three. Each exterior vertex
sees $X$ in a constant colour, ruling out exactly two core vertices.
With three or four core vertices an outside vertex would have three
neighbours of one colour. Thus the core count is zero, one or five.

With zero, the red sets $Y,S,Q$ have sizes $2,2,1$ in some order.
Two each in $Y,S$ give a blue four-cycle. Otherwise the singleton in
$Y$ or $S$ already has both blue neighbours across $YS$, giving a red
triangle with the two in $Q$. With one core vertex, its blue neighbours
are both in $Y$. Its red neighbours must see each other in blue and
hence lie one each in $S,Q$. The vertex in $S$ has three blue neighbours.

With five, constancy or nesting prevents a repeated block other than
$4$. Two in $4$ would be nonadjacent in the blue cycle. Each has a
private neighbour and the two private neighbours are adjacent. Only
$0,5$ can distinguish the pair, and neither alone can supply both
private neighbours by nesting. But $05$ is red. Thus the five blocks
are distinct. Using both $0,1$ requires all four of $3,4,2,5$ as their
blue neighbours. Without $0$, block $2$ already sees $1,4$ in blue,
so $23$ is red and $3$ can see only $5$ in blue. Without $1$, block $0$
needs $4$ in blue, so $4$ already sees $0,2$ in blue. Then $45$ is red
and $5$ can see only $3$ in blue.

\emph{Two vertices in $T$.}
A third is impossible. The other three vertices must be in $Y$ or
$D_2$, with at most one in $Y$ since $TYY$ is absent. Every retained
pair in $D_2$ is blue, as is $XY$, giving a blue triangle.

\emph{One vertex in $T$.}
Among the other four at most one lies in $Y$. All their pairs within
$S\cup Q$ must be red, since a blue $SQ$ pair makes $TSQ$ blue.
Three vertices there give a red triangle, and two give one with a
necessarily present core vertex. With exactly one there, all core pairs
must be blue, giving a blue triangle in $X$ or with the vertex in $Y$.
If only $Y$ meets the four outside $X$, the three core vertices must
instead form a red triangle.

We are left with four core vertices avoiding $00,11,05,13,24$.
The last three forbidden pairs partition the blocks, so some block
repeats. None occurs three times by its constant internal colour.
For a repeated $2$, each remaining vertex needs a blue neighbour in
that red pair. Only $1,3$ qualify since $24$ is forbidden. They cannot
mix and $1$ cannot repeat, so both lie in $3$. Their nonempty blue
neighbourhoods in the repeated pair intersect by nesting, giving a blue
triangle. For repeated $4$, the candidates $0,5$ similarly force two
in $5$ and a blue triangle. For repeated $3$ or $5$, each other vertex
needs a red neighbour in that blue pair. The bans on $13,05$ leave
$2,4$, which cannot mix. Their internal pairs are red, and their
nonempty red neighbourhoods in the repeated block are nested. This
gives a red triangle.
\end{proof}

The compact and unit constructions satisfy Lemma~\ref{lem:k5free}.
Together with their counts this proves Theorem~\ref{small}.

\term{A common calculation for both density bounds}
We now subdivide the core to reduce its degree errors without changing
the cover. Put $x=V_0$ and use the initial degrees $d_i$ to define
\[
 g=t+2A-d_2-d_3,\qquad \lambda=t+2A-d_4-d_5.
\]
Give each block a local mass coordinate starting at zero. Turn $04$
red on the first $H$ of block $4$. For rows at coordinate $r$ in $2,4$,
respectively, turn blue the prefixes in $3,5$ of lengths
\[
 R_{23}(r)=(g-r)_+,\qquad
 R_{45}(r)=(\lambda-r+x\ind_{r<H})_+ .
\]
Assume $0<g<\min(V_2,V_3)$, $0<H<\lambda<V_4$ and
$x+\lambda<V_5$. Both profiles are nonincreasing, so Lemma~\ref{lem:k5free}
applies to their finite strip versions.

\begin{lemma}[Gain of monotone prefix profiles]\label{lem:profiles}
Under these width conditions, the increase over the unsplit $G$ is
\begin{equation}\label{profiles}
 (g^3+\lambda^3)/3+2xH(d_0-d_5-H).
\end{equation}
For rational data, finite free patterns with the same exterior loss
approach this gain.
\end{lemma}
\begin{proof}
For any decreasing prefix lengths $R$, the integral of squared column
degrees contributed by these prefixes is $2\int rR(r)\,\dd r$.
Indeed the overlap of rows $r,s$ is $R(\max(r,s))$. Expanding the
degree squares in \eqref{profit}, the change on $23$ is therefore
\[
 \int\big[2(g-r)R(r)-R(r)^2\big]\,\dd r .
\]
The linear term before charging the columns is $2gR$ because both
endpoints gain blue degree. Losing $04$ costs
$2Hx(t+2A-d_0-d_4)+xH^2+Hx^2$. On $45$ the same integral applies with
$g$ replaced by $\lambda+x\ind_{r<H}$, since these rows lost $x$.
Completing squares yields $g^3/3$ and
$\lambda^3/3+Hx(2\lambda+x-H)$ for the two integrals. Subtracting the cost of losing $04$
gives \eqref{profiles}.

The integral identities also hold for step functions.
For rational data, partition rows at the breakpoints and into rational
strips of mesh tending to zero, use midpoint heights and split columns
at those heights. The resulting finite patterns are free. The integrals
converge by Riemann summation, and the exterior loss is unchanged.
Taking the blow-up limit for each pattern first proves the limiting bound.
\end{proof}

\term{The five-clique bound}
Use blue $Q$ loops and take
\[
 V=(215477866,195905665,465694541,265977415,485266641,270365736).
\]
Use $m=218$ matched pairs $Y_i,Q_i$. The blue incidences to $Q$ are the
matching and all of $SQ$, with $S$ a single label. Put
\[
\begin{gathered}
 t=10^8,\quad A=670348308,\quad b'=335368553/m,\quad w(Y_i)=1795603255,\\
 q=A+b',\qquad Q_i=q/m,\qquad s=y+t+A-z-b'.
\end{gathered}
\]
Then $N=784423715796$. Directly the exterior loss is
$y(b'-q/m)^2+s(b')^2+q(b'+h-w(Y_i)-q/m)^2$.
The parameters give
\[
 g=7703293,\qquad \lambda=27275393,\qquad H=(d_0-d_5)/2=9497620.
\]
They satisfy the width conditions of Lemma~\ref{lem:profiles}. Substituting the unsplit
value from \eqref{profit} plus $(g^3+\lambda^3)/3+2xH^2$ gives exactly
$\delta_5$ in Theorem~\ref{bounds}. Proposition~\ref{scale} gives the
assertion on $c^*$.

\term{A finite realization}
Write $V=(a,b,c,d,e,f)$ and take
\[
 (u,v,w)=(416394,791466,725626),\qquad j=a+(v+w)/2.
\]
In blocks $2,3$ take $18$ strips of width $u$ each, in block $4$ take
$12$ of width $v$ then $24$ of width $w$, and in block $5$ take
$24$ of width $w$, one of width $j$ and $11$ of width $v$.
Append one residual strip to each block. Starting at index zero, make
$23$ and $45$ blue exactly when the index sum is below $18$ and $36$,
respectively. Make $04$ red exactly on the first $12$ strips of $4$.
All other data, including $K,D_2$, are inherited. This gives $114$ core labels.
With the same exterior the $552$ labels give excess
\[
 \delta_{5,\mathrm{fin}}=
 \frac{11321975947459523074015704063195277}
 {2933928969298410802694006027133903949936478208}
 >3.85898093169\cdot10^{-12}.
\]
The verifier counts the triples directly and independently checks
the degree formula. On the matching it groups indices of equal weight.
A triple using the first $j$ indices of a group of size $r$ represents
$\binom rj$ increasing relabellings, with the usual $1,3,6$ permutation
factor according to the number of distinct labels.

\section{Three destinations for six-clique avoidance}\label{six}
The six-clique bound in Theorem~\ref{bounds} comes from allowing a
five-clique inside one slot and blocking every possible sixth vertex.
In the directed cycle of Keevash and Mubayi \cite[Section~9]{Keevash},
each slot omits its internal triples and every triple formed by a pair
in that slot and a vertex in the next. Ma and Zhao
\cite[Section~3]{MZ} exchange two destinations according to pair colour.
We use a third destination so that selected pairs can block two slots
at once, as shown in Figure~\ref{fig:k6}. After checking freeness we
count the gain and bound what two destinations can achieve at the
comparison masses.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(156,64)
\small
\put(42,56){\makebox(0,0){\fcolorbox{cblue}{cbg}{\makebox(29,9){$\mathcal{A}=X\cup Q\cup S$}}}}%
\put(75,36){\circle{10}\makebox(0,0){$\mathcal{B}$}}%
\put(62,8){\makebox(0,0){\fcolorbox{cblue}{cbg}{\makebox(29,9){$\mathcal{C}=Y\cup T\cup P$}}}}%
\put(22,8){\circle{10}\makebox(0,0){$\mathcal{D}$}}%
\put(9,36){\circle{10}\makebox(0,0){$\mathcal{E}$}}%
% Three unchanged destinations.
{\color{cgray}%
\put(74,30){\vector(-1,-2){8}}%
\put(19,13){\vector(-1,2){8.5}}%
\put(11,42){\vector(4,3){15}}%
\put(91,46){\vector(1,0){13}}}%
\thicklines
{\color{cblue}%
\put(56,50){\vector(4,-3){14}}%
\put(46,8){\vector(-1,0){18}}%
\put(91,37){\vector(1,0){13}}}%
{\color{cred}%
\multiput(44,50)(-1.55,-3.1){9}{\qbezier(0,0)(-.55,-1.1)(-1.1,-2.2)}%
\put(30,22){\vector(-1,-2){4}}%
\multiput(60,14)(1.5,3){4}{\qbezier(0,0)(.525,1.05)(1.05,2.1)}%
\put(66,26){\vector(1,2){4}}%
\multiput(91,28)(3,0){3}{\line(1,0){2}}%
\put(100,28){\vector(1,0){4}}}%
% A selected pair omits two slots. Keep its arrows separate from the exchanges.
{\color{cgold}%
\put(30,50){\vector(-4,-3){16}}%
\put(34,50){\vector(-1,-3){12}}%
\put(91,19){\vector(1,0){13}}%
\linethickness{1.55pt}%
\qbezier(30,50)(23,44.75)(16,39.5)
\qbezier(34,50)(28.4,33.2)(22.8,16.4)
\qbezier(91,19)(96,19)(101,19)}%
\put(91,56){\makebox(0,0)[l]{\textbf{Omitted destinations}}}%
\put(108,46){\makebox(0,0)[l]{Cyclic rule}}%
\put(108,37){\makebox(0,0)[l]{Ordinary blue pair}}%
\put(108,28){\makebox(0,0)[l]{Red pair}}%
\put(108,19){\makebox(0,0)[l]{Selected $11$-pair}}%
\footnotesize
\put(91,9){\makebox(0,0)[l]{A selected pair keeps $\mathcal{B}$ and}}%
\put(91,4){\makebox(0,0)[l]{blocks both $\mathcal{D}$ and $\mathcal{E}$.}}%
\end{picture}
\caption{Each arrow forbids a third vertex in its target slot.
In the five-clique of type $(1,1,2,3,0)$ in $\mathcal{A}$, the selected
$11$-pair blocks $\mathcal{D}$ and $\mathcal{E}$, while an ordinary
blue pair blocks $\mathcal{B}$. Lemma~\ref{lem:k6free} excludes all
six-cliques, including extensions within the two modified slots.}
\label{fig:k6}
\end{figure}

Use five slots $\mathcal{A},\mathcal{B},\mathcal{C},\mathcal{D},\mathcal{E}$ with
$\mathcal{A}=X\cup Q\cup S$ and $\mathcal{C}=Y\cup T\cup P$
(following Ma and Zhao, $P$ denotes the padding class in $\mathcal{C}$).
Give $X,Y,T,P,Q,S$ masses
$z,y,1,p,q=p+b,s=a-z-q$, where $a=y+1+p+2u$. Thus the slot masses in
alphabetical order are $a,a+2u,a-2u,a,a$, of sum $5a$.

\term{Triple rule}
Inside $\mathcal{A}\cup \mathcal{C}$ start with mixed triples. Outside $XX$ the red pairs
are $QX,SX,QQ,SS$, $YY,TY$, $PX,PQ,PS$ and the red $YQ$ pairs.
Split $Y,Q$ separately into $m$ equal parts, colouring $Y_iQ_l$ blue
if $l-i$ modulo $m$ is below $j$, where
\[
 f=j/m=(p+2b+z-1-2u)/(y+p+b).
\]
Still within these two slots, for triples containing $T$ but no $P$,
omit $TTT$, use $TT$ exactly
with $Y$ and $D_2$, and with one $T$ omit just $YY,QS$ and the $XX$
pairs in $K$. We specify below a set $Z$ of selected blue pairs inside
block $1$. Remove them from $K$, include them with $Y$, and add the blue
core triples containing both a selected and an ordinary blue pair.
These are precisely a selected pair with a vertex of $2$ or $5$.

For triples meeting $\mathcal{B},\mathcal{D},\mathcal{E}$, omit $\mathcal{B}\mathcal{B}\mathcal{B},\mathcal{D}\mathcal{D}\mathcal{D},\mathcal{E}\mathcal{E}\mathcal{E}$ and $\mathcal{B}\mathcal{B}\mathcal{C},\mathcal{D}\mathcal{D}\mathcal{E},\mathcal{E}\mathcal{E}\mathcal{A}$.
For an $\mathcal{A}\mathcal{A}$ pair omit destination $\mathcal{B}$ if blue and $\mathcal{D}$ if red, except
that a selected pair omits both $\mathcal{D},\mathcal{E}$ and keeps $\mathcal{B}$. A $\mathcal{C}\mathcal{C}$ pair omits
$\mathcal{D}$ if blue and $\mathcal{B}$ if red. Keep every remaining triple.
Omitting $\mathcal{E}$ alone on a selected pair would give a six-clique with
$\mathcal{B},\mathcal{B},\mathcal{D},\mathcal{D}$. Relative to an ordinary blue pair, the extra cost after
restoring $Y$ is $2a-(a+2u)-y=p+1$ per ordered pair, with the three
positions for the last vertex suppressed.

\term{Exact data}
Let $w_0,\ldots,w_5$ be the block totals in $X$. Read the entries
of each column below in order and divide by $10^{10}$. The second
column of numbers specifies the comparison lift, which uses $Z=\varnothing$.
\begin{center}\small
\begin{tabular}{@{}crr@{}}
\toprule
 & Three destinations & Two destinations\\
\midrule
$w_0,w_1$ & $21460365631,19368889657$ & $21500734176,19534362648$\\
$w_2,w_3$ & $46229375525,26541269532$ & $46501733976,26565007904$\\
$w_4,w_5$ & $48320851501,26762592750$ & $48468105504,26998611680$\\
$H,p$ & $1094684547,66568998845$ & $967565588,66880778551$\\
$b,u$ & $111606424,55858242$ & $111821248,55965589$\\
$y$ & $73164198770112$ & $73723681804987$\\
\bottomrule
\end{tabular}
\end{center}
Here $H$ is again the width of the red strip on $04$.
Start with the six blocks of Section~\ref{five},
writing $d_i$ for their initial blue degrees, and put
\[
 x=w_0,\quad g=1+2p-d_2-d_3,\quad \lambda=1+2p-d_4-d_5,\quad
 \ell=1+p-d_1
\]
with $\ell$ replaced by zero for the lift. Use local mass coordinates
starting at zero. In the limit make $23$ blue below coordinate sum $g$,
and make $04$ red on the first $H$ of $4$. Row $r$ of $4$ sees a blue
prefix of $5$ of length $(\lambda-r+x\ind_{r<H})_+$.
Within $1$ make pairs below coordinate sum $\ell$ selected blue.
Here $0<g<\min(w_2,w_3)$, $0<H<\lambda<w_4$, $x+\lambda<w_5$ and
$0\le\ell<w_1$. For the direct construction $f=35051977115/10461554196483$.

For a triangle of side $v>0$ take $n$ strips of width $2v/(2n+1)$ on
each axis, then a residual strip. Use index sum below $n$, starting at
zero. This implements $23$ and the symmetric triangle in $1$.
In $4$ take $n$ equal strips on $[0,H]$, then $n$ of width
$2(\lambda-H)/(2n+1)$ and a residual strip. Use midpoint heights of the
displayed prefix function on the first $2n$ strips and zero on the last.
Writing the positive heights as $\eta_0,\ldots,\eta_{2n-1}$ in decreasing
order, partition $5$ from $[\eta_0,w_5]$ down to $[0,\eta_{2n-1}]$.
With consecutive indices from zero, row $i$ sees columns $j>i$. These rational patterns admit proportional blow-ups.

\term{Why five-cliques help}
In the direct construction take two vertices of the first strip of $1$,
one from each of the first strips of $2$ and $3$, and one from $0$.
These form a five-clique. In particular $112$
is a newly admitted blue triple. Sending the selected pair only to
$\mathcal{B}$ as an ordinary blue pair would allow $\mathcal{E}$ to extend this clique.
The extra omissions keep the new triples, whose net contribution we
compute below.

\begin{lemma}[$K_6$-freeness of the three-destination rule]\label{lem:k6free}
Every finite refinement just specified is $K_6$-free, including the
two-destination lift.
\end{lemma}
\begin{proof}
Suppose there is a six-clique. Let $n_{\mathcal{A}},n_{\mathcal{B}},n_{\mathcal{C}},n_{\mathcal{D}},n_{\mathcal{E}}$ count its vertices
in the five slots, respectively. Write $\mathcal{C}_0=Y\cup T$.
On any subset of the clique in $\mathcal{A}\cup \mathcal{C}_0$ with no selected pair the triple rule
is precisely that of Section~\ref{five}, with red $Q$ loops and blue
$SQ$. By Lemma~\ref{lem:k5free} such a subset has size at most four.

Inside $\mathcal{C}$ all triples must be mixed. Without $P$ the only possible
triple is $TTY$. Two vertices of $P$ cannot occur with any third
vertex of $\mathcal{C}$, since all their pairs there are blue. With one in $P$,
the remaining $\mathcal{C}_0$ pairs must all be red, so there are at most two
further vertices. Thus $n_{\mathcal{C}}\le3$, and if $n_{\mathcal{C}}=3$ with $P$ present the
other pair is red, of type $YY$ or $YT$.

In $\mathcal{A}$ the only departures from the mixed rule are selected $11$ pairs
with $2$ or $5$. At most three vertices lie in $1$. Indeed, among four
strip indices the least sees all others in blue if the two extremes
sum to less than $n$, and otherwise the greatest sees all others in
red. Avoiding a monochromatic triangle at that vertex forces one on
the other three. This works with ties, and the lift has only red pairs
there. Since three selected pairs would form a forbidden blue triangle
in $1$, all selected pairs, if present, share an endpoint.

Two combinations of pairs are impossible.
\begin{itemize}
\item An ordinary blue $\mathcal{A}\mathcal{A}$ pair with a red $\mathcal{C}\mathcal{C}$ pair.
The latter contains $Y$. An ordinary blue core pair makes a missing
blue triple with $Y$. The only other ordinary blue pair is $SQ$.
With $YT$ it gives the missing $TSQ$. With $YY$, at least one $YQ$ pair
must be blue to avoid a red $YYQ$, giving a blue $SQY$.
\item A red $\mathcal{A}\mathcal{A}$ pair with a blue $\mathcal{C}\mathcal{C}$ pair.
Any vertex of $P$ makes a red triangle with that $\mathcal{A}\mathcal{A}$ pair.
Otherwise the blue pair is $TT$, forcing both $\mathcal{A}$ vertices into $D_2$,
where every pair allowed with $T$ is blue.
\end{itemize}
The destinations give
\[
 n_{\mathcal{B}},n_{\mathcal{D}},n_{\mathcal{E}}\le2,\qquad n_{\mathcal{B}}=2\implies n_{\mathcal{C}}=0,\qquad
 n_{\mathcal{D}}=2\implies n_{\mathcal{E}}=0,\qquad n_{\mathcal{E}}=2\implies n_{\mathcal{A}}=0.
\]

\emph{A selected pair occurs.}
Now $n_{\mathcal{D}}=n_{\mathcal{E}}=0$. If $n_{\mathcal{B}}=0$ and $P$ is absent, deleting a common endpoint
of all selected pairs leaves a forbidden five-clique in $\mathcal{A}\cup \mathcal{C}_0$.
If $n_{\mathcal{B}}=0$ and $P$ occurs, all $\mathcal{A}\mathcal{A}$ pairs must be blue. Four such
vertices are impossible since every triple would need exactly two
vertices in $1$ and one in $2$ or $5$. Hence $n_{\mathcal{A}}=n_{\mathcal{C}}=3$. The $\mathcal{A}$ triple
contains an ordinary blue pair, incompatible with the red pair in $\mathcal{C}$.

If $n_{\mathcal{B}}>0$, all $\mathcal{A}\mathcal{A}$ pairs are red or selected and all $\mathcal{C}\mathcal{C}$ pairs are
blue. Thus $n_{\mathcal{C}}\le2$. Deleting the common endpoint leaves only red pairs
in $\mathcal{A}$, so $n_{\mathcal{A}}\le3$. Since $n_{\mathcal{B}}=2$ forces $n_{\mathcal{C}}=0$, only $n_{\mathcal{B}}=1,n_{\mathcal{A}}=3,n_{\mathcal{C}}=2$
remains. The $\mathcal{A}$ triple must contain a red pair, incompatible with the
blue $\mathcal{C}\mathcal{C}$ pair.

\emph{No selected pair occurs.}
If $n_{\mathcal{B}}>0$, all $\mathcal{A}\mathcal{A}$ pairs are red and all $\mathcal{C}\mathcal{C}$ pairs blue. If $n_{\mathcal{D}}>0$,
the colours are reversed. Either condition gives $n_{\mathcal{A}},n_{\mathcal{C}}\le2$.
\begin{itemize}
\item If $n_{\mathcal{B}},n_{\mathcal{D}}>0$, both $n_{\mathcal{A}},n_{\mathcal{C}}\le1$ and $n_{\mathcal{B}}+n_{\mathcal{C}}\le2$. Also $n_{\mathcal{A}}+n_{\mathcal{D}}+n_{\mathcal{E}}\le3$,
since $n_{\mathcal{D}}=2$ forces $n_{\mathcal{E}}=0$ and $n_{\mathcal{D}}=1$ gives $n_{\mathcal{A}}+n_{\mathcal{E}}\le2$.
\item If $n_{\mathcal{B}}>0,n_{\mathcal{D}}=0$, then $n_{\mathcal{B}}+n_{\mathcal{C}}\le3$ and $n_{\mathcal{A}}+n_{\mathcal{E}}\le3$. Equality forces
$n_{\mathcal{B}}=n_{\mathcal{E}}=1$ and $n_{\mathcal{A}}=n_{\mathcal{C}}=2$, with a red $\mathcal{A}\mathcal{A}$ and a blue $\mathcal{C}\mathcal{C}$ pair.
\item If $n_{\mathcal{B}}=0,n_{\mathcal{D}}>0$, then $n_{\mathcal{D}}+n_{\mathcal{E}}\le2$ unless $n_{\mathcal{D}}=1,n_{\mathcal{E}}=2$, which forces
$n_{\mathcal{A}}=0$ and at most five vertices. Otherwise six require $n_{\mathcal{A}}=n_{\mathcal{C}}=2$,
with an ordinary blue $\mathcal{A}\mathcal{A}$ and a red $\mathcal{C}\mathcal{C}$ pair.
\item If $n_{\mathcal{B}}=n_{\mathcal{D}}=0$, then $n_{\mathcal{E}}=2$ forces $n_{\mathcal{A}}=0$ and at most five vertices.
Otherwise $n_{\mathcal{A}}+n_{\mathcal{C}}\ge5$, forcing $P$ to occur by Section~\ref{five}.
Now every $\mathcal{A}\mathcal{A}$ pair is blue, so $n_{\mathcal{A}}\le2$. This requires $n_{\mathcal{A}}=2,n_{\mathcal{C}}=3$,
again with an ordinary blue $\mathcal{A}\mathcal{A}$ and a red $\mathcal{C}\mathcal{C}$ pair.
\end{itemize}
The incompatible pairs exclude each equality case. This proves
freeness at every refinement, including the lift.
\end{proof}

\begin{lemma}[Ordered triple count for five slots]\label{lem:sixcount}
Let $V_i,D_i$ now denote refined masses and final blue core degrees,
$Z_w$ the ordered mass of selected pairs and $I$ the ordered mass of
added blue core triples. Write $K$ for the updated matrix. The excess
over $21/25$ is $3J_n/(5a)^3$, with
\begin{equation}\label{sixcount}
\begin{aligned}
 J_n={}&\sum V_iD_i-V^\top K V+m_D-(1+p)^2-\sum V_i(p-D_i)^2\\
 &+I/3-(p+1)Z_w-y(b-qf)^2-sb^2-q(q+z-1-yf-2u)^2-4pu^2 .
\end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
Put $c=a-2u$, $b_0=a+2u$, $W_0=a+c$.
Before the link and selected-pair edits, the missing mass divided by
three is
\[
 W_0^3/12+\sum w_i e_i^2+(b_0^3+2a^3)/3+b_0^2c+2a^3
 +a(a^2+c^2)+2u(a^2-R_{\mathcal{A}\mathcal{A}}+R_{\mathcal{C}\mathcal{C}}),
\]
where $e_i$ are red errors from $W_0/2$ inside $\mathcal{A}\cup \mathcal{C}$, and $R_{\mathcal{U}\mathcal{U}}$
counts ordered red pairs in $\mathcal{U}$. The last term charges the extra mass $2u$ for
pairs aimed at $\mathcal{B}$. Since $\sum_{\mathcal{A}} w_i e_i-\sum_{\mathcal{C}} w_i e_i=R_{\mathcal{A}\mathcal{A}}-R_{\mathcal{C}\mathcal{C}}-uW_0$,
expansion gives $20a^3/3+\sum w_i(e_i-\sigma_i u)^2$, with
$\sigma=1$ on $\mathcal{A}$ and $-1$ on $\mathcal{C}$. The shifted errors on $X,T,Y,S,Q,P$
are respectively $p-D_i,-1-p,b-qf,-b,q+z-1-yf-2u,2u$.
Applying the link edits as in \eqref{profit} and the extra pair cost
gives \eqref{sixcount}. The choice of $f$ minimizes the two squares
involving it by differentiation.
\end{proof}

\term{Summing the strips}
The core terms in the first line of \eqref{sixcount} have the form
of $G$ with $t=1$ and the degree target $A$ replaced by $p$. Thus
Lemma~\ref{lem:profiles} applies with width $H$ on $23,04,45$.

On $11$ the extra blue pairs and the reduction of $K$ contribute
$2Z_w$ together. Since each selected pair is admitted with all of
$2,5$ and there are three positions for the third vertex,
$I/3=(w_2+w_5)Z_w=d_1Z_w$. After the pair cost and degree square
the gain is
$\ell\int R-\int R^2$. By symmetry $\int R^2=2\int rR$, so this is
half the triangle functional and tends to $\ell^3/6$.
Each active interval of width $v'$ loses $(v')^3/12$ by midpoint
approximation of a line of slope $-1$. A triangle of side $v$ also
loses $(v/(2n+1))^3/3$ on the tail. Hence exactly
\[
 J_\infty-J_n=
 \frac{g^3/3+(\lambda-H)^3/3+\ell^3/6}{(2n+1)^2}
 +\frac{H^3}{12n^2}.
\]
Adding the limiting gains to the base count gives
$3J_\infty/(5a)^3=\delta_6$ for the direct rule. The verifier also
recovers this fraction by summing triples at $n=1,3,6$. At most two
$YQ$ bits occur in a triple and they are independent conditional on a
shared endpoint by equal cyclic degrees. Taking the blow-up limit at
each $n$ in Lemma~\ref{lem:k6free} and then passing to the limit in
Lemma~\ref{lem:sixcount} proves Theorem~\ref{bounds}.

\term{Comparison with the lift}
The tabulated lift has limiting excess between $3.686621\cdot10^{-14}$
and $3.686622\cdot10^{-14}$. The direct excess is about $1.146\%$ larger.
Lemma~\ref{lem:liftcap} gives a comparison even after optimizing
the exterior of this lift.

\begin{lemma}[Upper bound for two-destination lifts]\label{lem:liftcap}
Fix only the lift's $w_i,p$ and $w(T)=1$. Allow any feasible
$b,u,y,f$, width $H$ and decreasing prefix profiles on $23,45$, still
with $Z$ empty. Then the limiting excess is less than
$3.722\cdot10^{-14}$.
\end{lemma}
\begin{proof}
Completing the preceding squares maximizes the first
line of \eqref{sixcount} at the base value plus
\[
 (g^3+\lambda^3)/3+2xH(d_0-d_5-H),\qquad H=(d_0-d_5)/2.
\]
Here the positive-part profiles fit at the maximizing width. For
$H>\lambda$ the displayed expression needs a correction, since the
baseline $\lambda-r$ becomes negative. On that portion the gain from
the extra blue prefix per row is at most $(\lambda-r+x)_+^2\le x^2$, whereas the cost per row from $04$
is $2x(1+2p-d_0-d_4)+2xH+x^2$, larger for $H\ge\lambda$ since
$1+2p-d_0-d_4+\lambda=2\lambda+d_5-d_0>0$.
Thus no larger width helps. Call the maximum $U<2.47$.

Consider only positive gain. Then $4pu^2<U$, so $|u|<1$.
First exclude $0\le s<2p/3$. The $Q$ error is at least
$q+z-1-y-2u=p-s>p/3$ since $f\le1$. Hence $q<1$ by $U<2.47$
and $6<p<7$. But $b<1-p$ and $y=s+z+q-1-p-2u>z-3-p$,
so $y(b-qf)^2>U$ since $z>17$.

Put $R_0=p(p+z-1)$ and
\[
 R=q(q+z-1-yf-2u)-y(b-qf)=R_0-2pu-(s-2p)b .
\]
By Cauchy--Schwarz the $Y,Q$ losses sum to at least $R^2/(y+q)$,
where $y+q>0$ by the same mass identity. Apply Cauchy--Schwarz again to
\[
 \left(\frac{R}{\sqrt{y+q}},\sqrt{s}\,b,2\sqrt p\,u\right),
 \qquad
 \left(\sqrt{y+q},\frac{s-2p}{\sqrt{s}},\sqrt p\right).
\]
Their dot product is $R_0$, including at $s=2p$. Thus the exterior
loss is at least
\[
 \frac{R^2}{y+q}+sb^2+4pu^2
 \ \ge\ \frac{R_0^2}{2a-1-2u-z-4p+4p^2/s}
 \ >\ \frac{R_0^2}{2a},
\]
since $s\ge2p/3$ and $1-z+2p<0$.
Maximizing $3(U-R_0^2/(2a))/(5a)^3$ at $a=2R_0^2/(3U)$ gives
less than $3.722\cdot10^{-14}<\delta_6$.
\end{proof}
This comparison leaves the joint optimum over the six masses and $p$ open.

\section{Exterior degree errors and the sign matrix}\label{sign}
To prove Theorem~\ref{transport}, we divide all masses by $A$ and
$G$ by $A^3$, keeping the same letters so that $A=1$.
The exterior has to balance degrees on both sides of a sign matrix
whose entries record pair colours. Small errors on the columns force
a large weighted sum of square roots, while low rank would force
the rows to pay more squared error than the core can afford.
This gives the label minimum. Centring the errors then bounds the
density gain and, by parity, the total integral mass.

All decimals in this proof are exact. Let $\mathbf{v}$ list the $Y,S$ masses, $L=\sum v_i$ and
$\mathbf{a}=(Q_1,\ldots,Q_k,B)^\top$ with $\sum a_j=2$ (renumbering from one).
In column $j$ of $W$ put $+1$ for blue to $Q_j$, $-1$ for red.
Append column $*$ equal to $+1$ on $Y$ and $-1$ on $S$. Set
\[
\begin{gathered}
 \mathbf{b}=W\mathbf{a},\qquad \mathbf{p}=W^\top\mathbf{v},\qquad
 \mathbf{e}=\mathbf{c}-\mathbf{p},\\
 c_j=h+q-2Q_j\ind_{\{\text{blue loop at }j\}},\qquad c_*=h-B.
\end{gathered}
\]
Then $e_*=0$ since $y-s=h-B$. Red mass from row $i$ to $Q$ is
$(q-\sum_{j\ne *} W_{ij}Q_j)/2$. Add $y+t$ on $Y$ or $s+z$ on $S$
and subtract $N/2$ to get error $-b_i/2$. For column $j$ the red
mass to the rows is $(L-p_j)/2$. Adding $z+q$ minus the blue loop
mass gives error $e_j/2$ after centring. With $H_r=\sum v_i b_i^2$,
$H_c=\sum a_j e_j^2$, $H=H_r+H_c$, positive excess implies
\begin{equation}\label{energy}
 \delta=\frac{3(4G-H)}{4N^3},\qquad H<0.0332,\qquad
 C=\mathbf{a}^\top\mathbf{c}=\mathbf{v}^\top\mathbf{b}+\mathbf{a}^\top\mathbf{e},\qquad C^2\le(L+q)H .
\end{equation}
The last step omits the zero side error in Cauchy--Schwarz.

\begin{lemma}[Exterior energy concentration]\label{lem:conc}
Under the hypotheses of Theorem~\ref{transport}, if $h\ge2.44$
then $a_j<1.02$ for all $j$, and $Q_j+B<1.06$ and
$c_j\ge h+B-0.12$ for each ordinary column. Moreover
\begin{equation}\label{conc}
 C\ge 2h-0.24,\qquad
 \sum a_j\sqrt{c_j}\ge B\sqrt{h-B}+(2-B)\sqrt{h+B-0.12}>3.
\end{equation}
\end{lemma}
\begin{proof}
Since $h\ge2.44$, $C\ge2h+q^2-2\sum Q_j^2-B^2\ge2h-4$,
so $L>21$. Any $a_j\ge1.02$ forces $|b_i|\ge2(a_j-1)$ on every
row, impossible. Put $x=Q_j+B-1$. If $x>0$, rows positive at $j,*$
have mass at least $(p_j+p_*)/2\ge h-x-e_j/2$, since the first
expression subtracts the mass negative at both. On these rows $b_i\ge2x$.
Hence
\[
 H\ge4x^2(h-x-e_j/2)+Q_j e_j^2\ge4x^2(h-x)-x^4/Q_j .
\]
For $0.06\le x\le1$, $Q_j\ge x-0.02\ge2x/3$, giving at least
$4x^2(h-11x/8)$, increasing and already above $0.0332$ at $0.06$.
Thus $Q_j+B<1.06$ and $c_j\ge h+B-0.12$. It remains to check \eqref{conc}.
Indeed $B(h-B)+(2-B)(h+B-0.12)$ and the radical expression are
concave on $[0,1.02]$ by differentiation. The endpoints suffice, taking
$h=2.44$ in the second comparison. To compare $\sqrt x+\sqrt y$ to
$3$, test the sign of $9-x-y$ before comparing its square with $4xy$.
\end{proof}

\term{Why rank controls the square roots}
For $p_j\ge1$ we want to control $\sum_j a_j\sqrt{p_j}$ by the
row energy $\sum_i v_i b_i^2$. The column sums $p_j$ may fall below
one, so we continue the square root linearly there. A counterexample
of rank at most nine would reduce, by eliminating dependent rows and
columns, to an invertible matrix of order at most nine. After normalizing
$\mathbf{a}$ to have sum one, we cut the simplex by the signs of
$W\mathbf{a}$. Within this polytope absolute row sums average without
cancellation. At a vertex $\mathbf{u}$, the tight rows determine the
coordinates by determinant ratios. Hadamard and Gram bounds through
support eight keep nonzero row sums away from zero, so their squares
control their magnitudes. At order nine Cauchy--Binet bounds the
combined cost of the different denominators.

\begin{lemma}[Small-support denominator bound]\label{lem:supp8}
Let $\mathbf{u}$ be a nonnegative vector of sum one with support of
size $m\le8$. Suppose $m-1$ rows of a sign matrix $W$ vanish on
$\mathbf{u}$ and are independent on its support. Then each nonzero
entry satisfies $|(W\mathbf{u})_i|\ge1/21$.
\end{lemma}
\begin{proof}
Choose a nonzero entry $(W\mathbf{u})_i$ and restrict the vanishing
rows $H$ and the test row $g=W_{i,\cdot}$ to the support.
Since $H\mathbf{u}=0$ and $\mathbf1^\top \mathbf{u}=1$ on these coordinates, expansion
in the last row gives
\[
 T=\begin{pmatrix}H\\\mathbf1^\top\end{pmatrix},\qquad
 Z=\begin{pmatrix}H\\g\end{pmatrix},\qquad
 |(W\mathbf{u})_i|=|\det Z|/|\det T|.
\]
Row subtraction makes both determinants divisible by $2^{m-1}$.
Hadamard's bound $m^{m/2}/2^{m-1}$ for the normalized determinant is
at most $18$ through order seven and $32$ at eight. A violation thus
requires $m=8$, $|\det Z|=128$ and $D=|\det T|/128\ge22$.

The Gram matrix $M=TT^\top/8$ of unit rows has
$\det M=D^2/1024\ge121/256$. Partition the rows by parity of their
negative counts, with sizes $p\le q$. The inner product of two sign rows is eight
minus twice their Hamming distance. Thus within a part the correlations
are zero or $\pm1/2$ (no parallel rows), and across parts the magnitudes
are $1/4$ or $3/4$. The determinant is the product of squared residual
lengths in any Gram--Schmidt order. Taking a pair of magnitude $3/4$
first would give at most $7/16$, so all cross magnitudes are $1/4$.

If $p\ge2$ and one part of size $s$ is orthogonal, put it first.
Projecting onto it gives
\[
 \det M\le(1-s/16)^{8-s}\le(7/8)^6<121/256
 \qquad(2\le s\le6).
\]
Otherwise, with $p\ge2$, take a correlated pair from each part first.
Each pair costs a factor at most $3/4$, and each remaining row has a
predecessor in the opposite part. Thus
$\det M\le(3/4)^2(15/16)^4<121/256$.

Hence $p\le1$. Join correlated rows in the larger part. A forest with
three edges would give $\det M\le(3/4)^3<121/256$ by ordering parents
before children. A spanning forest therefore has at most two edges,
so at most four rows are nonisolated.

At most two isolated rows can belong to $H$. To see this, if $p=1$
switch signs of rows in the larger part to equalize their products
with the singleton. Apply the switches also to the corresponding rows
of $H$ in $Z$, leaving $g$ fixed. Parities and absolute determinants
are unchanged. Every order-seven sign minor is divisible by $64$,
so $2Z^{-1}$ is integral. Writing $\boldsymbol{\varepsilon}_i$ for the $i$th
coordinate vector, we see that $\mathbf{w}=2Z^{-1}\boldsymbol{\varepsilon}_8$ is integral,
$H\mathbf{w}=0$ and $g\mathbf{w}=2$. For isolated rows $H_i$ in the larger part the
\emph{signed} integers $d_i=gH_i^\top/2$ all have the same parity,
since the distances to $g$ do. Among three, two would agree modulo four.
For these $i,j$,
\[
 8Z^{-1}(\boldsymbol{\varepsilon}_i-\boldsymbol{\varepsilon}_j)=H_i^\top-H_j^\top-(d_i-d_j)\mathbf{w}.
\]
Indeed applying $H$ to the right side gives $8$ and $-8$ in
positions $i,j$ and zero elsewhere by isolation and the singleton
switch. Multiplication by $g$ gives zero. The left side is divisible
by four, forcing $H_i\equiv H_j\pmod4$, impossible for distinct sign rows.

Of at least $q-4$ isolates at most one lies outside $H$. Thus $q=7$
with three isolates and four nonisolated rows, necessarily two disjoint
edges. Order the isolates first, then the singleton, then the two pairs.
This gives $\det M\le(1-3/16)(3/4)^2=117/256<121/256$, a contradiction.
\end{proof}

\begin{lemma}[Order-nine Cauchy--Binet bound]\label{lem:ord9}
For an invertible sign matrix $W$ of order nine, put
$r_i=|(\mathbf1^\top W^{-1})_i|$ and $d'_i=\max(21,r_i)$.
Then $\sum_i d'_i\le298$.
\end{lemma}
\begin{proof}
Append a ones row to $W$ to form $X$. Put $J=X^\top X$,
$D=|\det W|/256$. By Cauchy--Binet, expanding each replaced row,
\[
 R=\det J/4^8=D^2(1+\textstyle\sum r_i^2)
\]
is an integer. Split columns by parity of their negative counts.
Within a part the off-diagonal products are $2\bmod4$, across parts
they are $0\bmod4$. A part of size $m$ has Gram determinant at most
$F_m=(8+2m)8^{m-1}$, with $F_0=1$. Indeed projection bounds the
determinant by the product of block determinants. A pair of magnitude
at least six gives at most $64F_{m-2}\le F_m$ by induction. Otherwise
all products have magnitude two. The leading $(m-1)$-block has largest
eigenvalue at most $10+2(m-2)$ by row sums, so the last Schur complement
is at most $10-4(m-1)/(10+2(m-2))=F_m/F_{m-1}$. This proves the claim
from $F_1=10$. Since $(8+2p)(8+2(9-p))$ is maximized at $p=4,5$,
we get $R\le F_4 F_5/4^8=9216$.

Now $\max(21,r)\le21+r^2/84$ by $(r-42)^2\ge0$.
If $D=1$, row replacement makes each $r_i$ integral and
\[
 \sum_i d'_i\le189+9215/84<299,
\]
so the sum is at most $298$. For $D\ge2$ the same estimate with
$2303$ in place of $9215$ gives less than $217$.
\end{proof}

\begin{lemma}[Sign-matrix inequality]\label{lem:signmatrix}
For any sign matrix $W$ of real rank at most nine and any nonnegative
vectors $\mathbf{v},\mathbf{a}$ of compatible sizes, put $f(x)=x$ for $x\le1$ and
$f(x)=\sqrt x$ otherwise. Write $\mathbf{p}=W^\top\mathbf{v}$. Then
\[
 \sum_j a_j f((W^\top\mathbf{v})_j)\le\sqrt{298\sum_i v_i(W\mathbf{a})_i^2}.
\]
The constant can be reduced to $269$ by the finite checks below.
\end{lemma}
\begin{proof}
First consider the analytic constant $298$. Assume strict violation
and remove zero coordinates. Move $\mathbf{v}$ along a
row dependence keeping $\mathbf{p}=W^\top\mathbf{v}$ fixed. The squared right side
is linear along the segment, so choose a nonincreasing endpoint.
For a one-sign dependence subtract the nonnegative direction to the first
zero. Likewise move $\mathbf{a}$ along a column dependence keeping $W\mathbf{a}$ fixed,
choosing an endpoint not decreasing the left side. For $\mathbf{d}\ge0$, $W\mathbf{d}=0$
this works by subtraction since $\mathbf{d}^\top f(\mathbf{p})\le \mathbf{d}^\top \mathbf{p}=0$.
Remove the resulting zero coordinates. Each step reduces support, preserving violation. Neither vector can
vanish. We arrive at an invertible square of order $n\le9$.

Normalize $\sum a_j=1$ and intersect the simplex with the weak sign
conditions on $W\mathbf{u}$ given by $W\mathbf{a}$, choosing either sign at zeros.
Write $\mathbf{a}$ as a convex combination of vertices $\mathbf{u}$ of this polytope,
by moving in both directions within each face until new equalities hold.
On a support of size $m$, a vertex has $m-1$ independent vanishing
rows restricted to that support, since otherwise a motion preserving
the sum and all tight constraints exists. The ones row completes a
basis, as it pairs to one with $\mathbf{u}$.

For $n<9$ put $d'_i=21$. For $n=9$ use $d'_i$ from
Lemma~\ref{lem:ord9}. In both cases $\sum_i d'_i\le298$.
Lemma~\ref{lem:supp8} handles vertices of support at most eight.
At full support of size nine the eight vanishing rows leave exactly one
nonzero entry of $W\mathbf{u}$, of magnitude $1/r_i$ since $\mathbf1^\top \mathbf{u}=1$.
Hence $d'_i|(W\mathbf{u})_i|\ge1$ at every vertex whenever the entry is nonzero.

\emph{Averaging.}
$f$ is concave and $f(x)\le\sqrt{x_+}$, so
\[
 \sum u_j f(p_j)\le f(\mathbf{v}^\top W\mathbf{u})\le\sqrt{\sum v_i|(W\mathbf{u})_i|}
 \le\sqrt{\sum v_i d'_i(W\mathbf{u})_i^2}\le\sum\sqrt{v_i d'_i}\,|(W\mathbf{u})_i|.
\]
The weak signs make the absolute values average exactly to $|(W\mathbf{a})_i|$.
Cauchy--Schwarz bounds their weighted sum by
$\sqrt{\sum d'_i}\sqrt{\sum v_i(W\mathbf{a})_i^2}$, contradicting strict
violation with constant $298$.

\term{Computer-assisted refinement}
We improve $21$ to $18$ in the support bound and in $d'_i$, then
bound $\sum d'_i$ by $269$. For support eight the only issue is
$|\det Z|=128$ and $D=|\det T|/128>18$.

Take the signed maximal minors of the seven vanishing rows divided by
$2^6$, choosing the common sign to give a positive vector $\mathbf{w}$.
Expansion gives a null vector proportional to $\mathbf{u}$, of sum $2D$.
Cauchy--Binet and the row norm bound give
$\sum w_i^2\le8^7/4^6=512$. Enumerate nondecreasing positive integer
partitions of $2D=38,40,\ldots,64$ into eight parts with this budget.
After choosing the next part, reject if the remaining sum squared
exceeds the remaining length times the remaining square budget.
For each of the $48834$ partitions fix the first sign positive and
enumerate subsets of the last seven negative positions. Some subset
must sum to $D\pm1$, and the sign rows for sum $D$ must span dimension
seven. Of the partitions, $8323$ pass the first test and have at least
seven such rows. Integer elimination gives rank below seven in every
case (\texttt{small\_support}).

Return to order nine and $D=|\det W|/256$.
If $D\ge2$ this gives $\sum r_i^2\le2303$. For $D=1$ suppose $R\ge7742$.
A nonzero cross product costs a factor at most $1-4^2/10^2$ by taking
those two columns first and then projecting each remaining column
against at least its own earlier block. Since $0.84\cdot9216<7742$,
the blocks are orthogonal. The product bound leaves smaller size
$p=2,3,4$, and for either size $m$ we have
$64F_{m-2}F_{9-m}<7742\cdot4^8$. Thus the within-block entries are
$\pm2$ off the diagonal.

Switch column signs so the first row off the diagonal in each block
is positive. Enumerate $2^{\binom{m-1}2}$ symmetric choices $U$ for
each block. If $\det U\cdot F_{9-m}\ge7742\cdot4^8$, enumerate the
$2^{m-1}$ restrictions $x$ of the appended row up to sign, recording
$(d,a')=(\det U,\det(U-xx^\top))$. Pair with $(e',b')$ for the other
block. Removing the appended row gives
$(\det W)^2=a'e'+b'd-de'$ by the rank-one determinant formula
$\det(M-xx^\top)=\det M(1-x^\top M^{-1}x)$, obtained by multilinearity.
For $p=2,3,4$ there are respectively $8,44,111$ distinct data pairs
with $de'\ge7742\cdot4^8$. No realizability assumption on the blocks is
needed since this enumeration contains every possible Gram matrix up
to the switches above. None gives $4^8$ for this square
(\texttt{large\_support}). Therefore $\sum r_i^2\le7740$ and each
$r_i$ is integral when $D=1$ by the minor formula.

If $k$ entries exceed $18$, then
$\sum d'_i\le18(9-k)+\sqrt{7740k}<270$ for $0\le k\le9$ when $D=1$.
Integrality gives $269$. For $D\ge2$ replacing $7740$ by $2303$ gives
the bound directly. The same averaging argument now gives the lemma
with $269$.
\end{proof}

\term{The analytic minimum}
We now combine Lemma~\ref{lem:conc} with Lemma~\ref{lem:signmatrix}.
For $h\ge8/3$ the radical lower bound in \eqref{conc} exceeds
$\sqrt{249/25}$. By monotonicity in $h$ and concavity in $B$, take
$h=8/3$ and test the endpoints. At zero the square is
$4(8/3-0.12)>249/25$. At $1.02$ the summands have squares
$x=214149/125000$, $y=256907/75000$, with
$4xy>(249/25-x-y)^2$. But all $c_j>1$, $f$ is $1$-Lipschitz and
$e_*=0$. Thus replacing $f(p_j)$ by $\sqrt{c_j}=f(c_j)$ increases
the weighted sum by at most $\sum_{j\ne *}Q_j|e_j|\le\sqrt{qH_c}$.
Rank at most nine would give
\[
 \sum a_j\sqrt{c_j}\le\sqrt{298H_r}+\sqrt{qH_c}
 \le\sqrt{300H}<\sqrt{249/25},
\]
using $300\cdot0.0332=249/25$. Hence there are at least ten rows
and nine ordinary columns. With six core labels and $T$ this requires
$26$ labels. The first compact pattern attains the minimum since
$h/A=1076/401>8/3$ and $G/A^3=526880/64481201<0.0083$.

With the computer-assisted constant, for $h\ge2.44$ the upper bound on the radical sum becomes
$\sqrt{269H_r}+\sqrt{qH_c}\le\sqrt{271H}<3$, contradicting
\eqref{conc}. This proves the wider rank and minimality assertions.

\begin{lemma}[Centred exterior energy bound]\label{lem:center}
Under the hypotheses of Theorem~\ref{transport}, suppose $h\ge2.678$
and $0<\lambda\le0.007$. Then
\begin{align}
 T_\lambda&=\sum v_i(b_i-\lambda)^2+\sum_{j\ne *}Q_j(e_j-\lambda)^2,
 \nonumber\\
 H&=2\lambda C-(L+q)\lambda^2+T_\lambda
 \ \ge\ 4h\lambda-(L+q+0.42)\lambda^2. \label{center}
\end{align}
\end{lemma}
\begin{proof}
Expand the squares, using $e_*=0$ and \eqref{energy}, for the identity.
By \eqref{energy} and \eqref{conc},
$s=(L-h+B)/2>((2h-0.24)^2/0.0332-2-h)/2>390$.
If $B\le0.25$, two columns above $0.55$ would each have $|e_j|<0.25$.
Their common positive rows have mass at least $h+q-Q_j-Q_l-0.25
\ge h-0.25$ and $b_i>0.2$, impossible. Thus
$\sum Q_j^2\le1.02^2+0.55(q-1.02)\le2(q-1)$ for $1.75\le q\le2$,
charging at most $1.02(1.02-0.55)$ above the linear bound.
This gives $C\ge2h$.

Otherwise set $u=1-B$, $x=\max Q_j-u<0.06$,
$w=(\lambda-2u)_+$ and $d=(2x-\lambda-w)_+$. Then
$-0.02\le u\le0.75$, $w\le0.047$, $d\le0.12$. Using
$\sum Q_j^2\le(1+u)(u+x)$ gives
\[
 C-2h\ge2u(1-u)-(1+u)(\lambda+w+d)\ge-\lambda^2-2w-1.004d .
\]
Indeed minimize the concave quadratic on $[(\lambda-w)/2,0.75]$.
The left value is $-2w-\lambda^2+\lambda w-(1+(\lambda-w)/2)d$ and the right
is nonnegative. On $S$, $b_i\le2u$, contributing at least $390w^2$
to $T_\lambda$. If $d>0$, a maximizing column has $Q_j=u+x\ge d/2$.
Rows positive on $j,*$ belong to $Y$ and have $b_i-\lambda\ge d$.
Together with that column they contribute at least
\[
 d^2(h-x-e_j/2)+Q_j(e_j-\lambda)^2
 \ge d^2(h-x-\lambda/2)-d^4/(16Q_j)\ge2.59d^2 .
\]
The zero case is immediate. Completing squares in $w,d$ proves
\eqref{center} since $2\lambda+4/390+1.004^2/2.59<0.42$.
\end{proof}

\term{The density ceiling}
For $h\ge2.68$ apply Lemma~\ref{lem:center} with $\lambda=0.004645$.
Put
$\beta=4(2.68)\lambda+2.26\lambda^2-0.0332>0$.
As $N=L+q+h+2t$, \eqref{center} gives
\[
 \delta\le\frac{3(N\lambda^2-\beta)}{4N^3}\le
 \frac{\lambda^6}{9\beta^2}=
 \frac{642827257939177921}{159549025104117261891216000000}
 <4.029026549\cdot10^{-12},
\]
maximizing at $N=3\beta/(2\lambda^2)$. For $h\ge2.678$ instead set
$\lambda=0.0332/5.356$ to obtain $N>5.356^2/0.0332+2.258>866$.

\term{Integral masses}
Use subscript zero for original units. All occupied label masses are
integers, with $t_0\ge1$, and
$N_0=A_0(L+q)+h_0+2t_0$. The $A_0 b_i,A_0 e_j$ on rows
and ordinary columns are twice signed degree errors, integers of the
parity of $N_0$. Thus $H\ge C/A_0$ by $m^2\ge m$ on integers, with
twice this bound for even $N_0$. Since $C\ge5.116$, $A_0>154$,
and for even $N_0$ already $N_0>866(10.232/0.0332)>141375$.

For odd $N_0$ put $\lambda=1/A_0$. Both $2u/\lambda$ and $2x/\lambda$
in the preceding proof are odd integers since $A_0$ is half-odd-integral
and $A_0B,A_0Q_j$ integral. Thus positive $w,d$ are at least $2\lambda$,
so $390w^2+2.59d^2\ge2\lambda(2w+1.004d)$. Keeping this saving in
\eqref{center} and using odd parity separately gives
\[
 H\ge4h\lambda-2\lambda^3-(L+q)\lambda^2,\qquad H\ge(L+q)\lambda^2 .
\]
Average these bounds, then use the first alone with $N=L+q+h+2t$,
to get respectively
\[
 2h_0A_0-1<0.0332A_0^3,\qquad
 N_0>4h_0A_0-2-0.0332A_0^3+h_0+2t_0 .
\]
For $A_0\ge166.5$ use $N>866$. Otherwise substitute the smaller
$h_0=\lceil2.678A_0\rceil$ in both tests. Of the half-integers from
$154.5$ to $165.5$ only $162.5,163.5,164.5,165.5$ survive the first.
At $t_0=1$ the smallest right side of the second test is
$141374.28125$ at $A_0=162.5$, $h_0=436$. Thus $N_0\ge141375$,
completing Theorem~\ref{transport}.

\section{An equality family outside the pair-colouring construction}\label{family}
Here we ask whether one can repeat the exceptional-link construction
on a different family of density $3/4$. A bijection in each direction
between two sides specifies where a doubled label can extend.
We first optimize the weights and measure how far the alternating
six-cycle is from any pair colouring. We then test insertions by
counting the pairs that a new link must omit, first on a random
sample after subdivision and then on the original labels for two
simultaneous insertions.

Take $k$ labels on each side $L,R$ and a permutation $\sigma$ interchanging
the sides. Within one side take precisely triples using exactly two labels.
Across sides take all triples on three labels and $iij$ exactly when
$j=\sigma(i)$.

\begin{lemma}[Density $3/4$ and non-colourability of the alternating family]\label{lem:altfam}
For $k\ge3$ the pattern is $K_5$-free and has maximum density $3/4$,
attained at equal weights. It admits a representation by $F(R)$
exactly when the two bijections are inverse.
\end{lemma}
\begin{proof}
A clique uses at most two labels per side and two vertices
per label. A $4+1$ split would require two doubled labels sending to the
same label. In a $3+2$ split the doubled label on the first side forces
both opposite vertices to its destination, which would then need two
destinations. This proves freeness. At unit weights the missing mass is
$2[k+k(k-1)(k-2)]+6k(k-1)=2k^3$.

Normalize the masses to sum one. Write $S_i$ for the mass of the side
containing $i$, $d=w(L)-w(R)$, $Z=\sum_L w_i^2-\sum_R w_i^2$ and
$D=\sum_i w_i^2(w_i-w_{\sigma(i)})$. Then
\[
 P=w(L)^3+w(R)^3-3\sum w_i^2(S_i-w_i)
    +3\sum w_i^2(1-S_i-w_{\sigma(i)}).
\]
Sort the two sides increasingly as $x_i,y_i$. Each sum of squared
source times destination is maximized by matching in order, since
uncrossing changes it by $(b^2-a^2)(v-u)\ge0$ for $b\ge a,v\ge u$.
Hence $D\ge\sum(x_i+y_i)(x_i-y_i)^2\ge Z^2$ by Cauchy--Schwarz, so
\[
 (P-1/4)/3=d^2/4-dZ+D\ge(d/2-Z)^2.
\]
Inverse bijections admit a colouring, using one colour on loops and
unmatched crossings and the other elsewhere. For noninverse bijections
there is an asymmetric crossing and, for $k\ge3$, one with neither
repeated type present. Since loops are forced equal within each side,
these crossings give contradictory loop requirements. Even an exact
colouring of sufficiently large classes would yield a label-constant
one on two representatives per label. Indeed to obtain monochromatic
cross pairs on two sets of size $s$, take $2s$ vertices on one side
and $s2^{2s}$ on the other. Some $s$ on the latter have the same
colour vector, constant on $s$ of the former. Iterate over class pairs
with starting sizes chosen backwards.
\end{proof}

Now fix $\sigma=(L_0,R_0,L_1,R_1,L_2,R_2)$ and equal weights.
Lemma~\ref{lem:altfam} rules out an exact representation. The split in
Figure~\ref{fig:alt6} attains the smallest possible error.

\begin{figure}[t]
\centering
\setlength{\unitlength}{1mm}
\begin{picture}(156,56)
\small
\put(30,48){\oval(36,13)\makebox(0,0){$L_0$\quad
 \colorbox{cbg}{$L_0^+$}\,\colorbox{cbgred}{$L_0^-$}}}%
\put(30,29){\oval(36,13)\makebox(0,0){$L_1$\quad
 \colorbox{cbg}{$L_1^+$}\,\colorbox{cbgred}{$L_1^-$}}}%
\put(30,10){\oval(36,13)\makebox(0,0){$L_2$\quad
 \colorbox{cbg}{$L_2^+$}\,\colorbox{cbgred}{$L_2^-$}}}%
\put(84,48){\circle{10}\makebox(0,0){$R_0$}}%
\put(84,29){\circle{10}\makebox(0,0){$R_1$}}%
\put(84,10){\circle{10}\makebox(0,0){$R_2$}}%
{\color{cblue}\thicklines
\multiput(49,48)(0,-19){3}{\vector(1,0){29}}%
\multiput(78,45.75)(0,-19){2}{\vector(-2,-1){30}}%
\qbezier(84,4.5)(84,1)(80,1)
\put(6,1){\line(1,0){74}}%
\qbezier(6,1)(2,1)(2,5)
\put(2,5){\line(0,1){39}}%
\qbezier(2,44)(2,48)(6,48)
\put(6,48){\vector(1,0){5}}}%
\put(99,48){\makebox(0,0)[l]{\textbf{Alternating cycle}}}%
\put(99,41){\makebox(0,0)[l]{$i\to j$ means $j=\sigma(i)$.}}%
\put(99,30){\makebox(0,0)[l]{\textbf{Closest pair colouring}}}%
\put(99,23){\makebox(0,0)[l]{Split each $L_i$ equally.}}%
\put(99,16){\makebox(0,0)[l]{\textcolor{cblue}{$L_i^+$ to $R_i$ is positive.}}}%
\put(99,9){\makebox(0,0)[l]{\textcolor{cred}{$L_i^-$ to $R_i$ is negative.}}}%
\end{picture}
\caption{Across the sides a doubled label $i$ forms an edge $iij$
only with the label at the head of its arrow. The halves describe
the colouring attaining distance $7/96$. All other crossings have
positive sign, as do pairs within an original label. Pairs between
distinct labels on the same side have negative sign.}
\label{fig:alt6}
\end{figure}

\begin{lemma}[Exact ordered edit distance to $F(R)$]\label{lem:edit}
The minimum ordered disagreement with $F(R)$ is $7/96$, even if
$F(R)$ must be $K_5$-free.
\end{lemma}
\begin{proof}
Let
$h_{ijk}=2H_{ijk}-1$ for the pattern indicator $H$. For an arbitrary
pair colouring by signs write $m_j(x)$ for the mean sign from $x$ to
label $j$, taking each label with its own probability measure. Put
\[
 Q=\sum_i\E_{x\in i}\sum_{j,k}h_{ijk}m_j(x)m_k(x).
\]
The mixed indicator on signs $a,b,c$ is $(3-ab-bc-ca)/4$. Substituting
in $H-h\ind_{\rm mixed}$ and conditioning on the common endpoint of
each pair of signs gives disagreement $(108+Q)/288$. On finite graphs
fill self-pairs arbitrarily and sample with replacement, at cost $o(1)$.

Draw one vertex per label independently. For the fifteen resulting
signs let $Q_0$ minimize the sum of the six forms over diagonal signs.
Each diagonal enters only its own form and has quadratic coefficient
$-1$, so using $m_i(x)$ instead cannot lower this minimum.
Products at different neighbours average correctly. For a repeated
off-diagonal neighbour the sampled square is one instead of $m_j^2$.
Thus for either sign $s$, writing $p_{ij}(x)$ for its probability to $j$,
\begin{equation}\label{sample}
 Q\ge\E Q_0-4\sum_{i\ne j}h_{ijj}\E_{x\in i}p_{ij}(x)(1-p_{ij}(x)).
\end{equation}

Let $n$ be twice the number of mixed side triangles, $A_s$ the number
of consecutive cycle edge pairs both of sign $s$ (cyclically),
$O$ the indicator of monochromatic side triangles of opposite signs and
$B_s$ the indicator that both are monochromatic of sign $-s$. We use
\[
 (Q_0+84)/4\ge n+A_s+3O-6B_s .
\]
For reproducibility, minimize each rooted form on its two diagonal
choices for each five-bit row. Sum these lookups over the $2^{15}$
symmetric sign assignments. For $s=-1$ the minima of
$(Q_0+84)/4-n-A_s$, indexed by the two positive side-edge counts
from zero to three, are
$\left(\begin{smallmatrix}0&2&3&3\\2&2&2&2\\3&2&2&0\\3&2&0&-6\end{smallmatrix}\right)$
(\texttt{edit}). Reversal handles $s=1$.
Choose $s$ minimizing $\Prb(B_s)$. Independence of the two side triangles
makes the product of the two opposite-colour probabilities equal to
$\Prb(B_+)\Prb(B_-)$. Thus $\E O\ge2\E B_s$.

At a root with same-side probabilities $p,q$, the sum of their variances
is at most $p+q-2pq$, the chance of different signs. Summing charges
at most $\E n$. Crossings outside the cycle have negative coefficients
in the sum of \eqref{sample}. Number labels in cycle order and let
$e_i(x,y)$ indicate sign $s$ on $i,i+1$, with outgoing probability
$q_i(x)$, incoming probability $p_{i+1}(y)$ and mean $u_i$.
The coefficient is positive at the receiver and negative at the sender,
so the cycle sum is $\sum_i(\E q_i^2-\E p_{i+1}^2)$. Now
\[
 u_i-\E q_i^2=\E[q_i(1-e_i)]
 \ge\E[(q_i-e_i)q_{i+1}]=u_i u_{i+1}-\E[p_{i+1}q_{i+1}],
\]
by considering $e_i=0,1$. Using $\E p_{i+1}^2\ge u_i^2$, this sum is
at most $\E A_s+3/4-\tfrac12\sum_i(u_i+u_{i+1}-1/2)^2$.
Thus $Q\ge-87$. For equality use positive signs within labels and
negative signs between different labels of the same side. All crossings
are positive except from the half $L_i^-$ of $L_i$ to all of $R_i$. Counting on
twelve half-labels gives $126/1728=7/96$ disagreement and no five-clique
among the $4368$ five-lists. This attains the bound.
\end{proof}

\term{One new class}
Give each old label mass one. Subdivide each arbitrarily into finitely
many types. Let $K$ be the ordered mass of missing pairs in the new
link, and $d$ the mass of double neighbours (vertices present with two
new vertices). Every old four-clique must contain a missing pair, as
must every old edge on double neighbours. These conditions suffice by
counting new vertices.

\begin{lemma}[Link bound for a single subdivided insertion]\label{lem:oneins}
With arbitrary finite subdivisions of the old labels and a single
unsplit independent new label, every $K_5$-free extension satisfies
\begin{equation}\label{one}
 K\ge9+(d-9/2)_+^2 .
\end{equation}
The maximum link density is $3/4$, and no inserted mass improves the
density of the base.
\end{lemma}
\begin{proof}
Draw two independent representatives per label using the prescribed
loop if their types coincide. Charge two for each missing pair within
a label and one otherwise. For total cost $W$ and number $r$ of double
neighbours, $\E W=2K$ and $\E r=2d$.

Here are the finite checks used in the argument. Without double constraints
there are exactly $24$ samples of missing pairs with $W\le17$, all of
cost $17$. They are covered by the six events below.
For $r=10,11,12$ the respective lower bounds are $19,20,23$.
To verify the latter, for each of the $79$ designated subsets impose
one clause of possible missing pairs for every old four-clique and every
old edge in the subset. Rotations and exchanges within labels preserve all
clauses and costs, reducing the $79$ subsets to six orbits. Branch on the first chosen pair of an unhit clause,
excluding earlier choices. Lower-bound further cost by charging each
remaining clause the least residual cost of an available pair and
subtracting that amount from all its available pairs. Every cover pays
at least the sum, since no pair is charged beyond its cost.

For the first check enumerate $2^{15}$ graphs per side up to swaps
within labels, rejecting a retained clique on two doubled labels.
A linked $2+2$ old clique needs a retained pair of distinct labels
on each side and all four cross pairs. Thus each such rectangle needs a missing cross
pair. A linked $3+1$ clique requires a retained triangle doubling a label and a
representative at its destination. For each such triangle and each of
the two representatives impose the corresponding three-pair clause.
These exhaust the possibilities. A matching of size $\nu$ among retained
off-diagonal pairs forces at least $\nu\tau$ cross omissions, where
$\tau$ is the opposite off-diagonal vertex-cover number, since each
matched pair must meet every opposite edge by an omission.
Also each distinct doubled source in the triangle clauses requires two
omissions to its own destination. Apply these bounds separately and
branch as above to budget $17$, pruning by disjoint clauses. Every
completed cover exhausts the budget. Restoring the two orbit sizes
gives the stated count (\texttt{sampled\_links}).

In each of the $24$ cheapest covers of the twelve vertices, a rotation
puts two different roles at $R_0$, with total cost $8+4+5=17<18$.
After fixing the eight draws outside $L_0,R_0$, independent sampling
cannot force those roles to occur once each. On each event below
of positive probability, the other outcomes bring the conditional
mean up to at least $18$ plus a penalty $2(p_{\mathrm{F}}-\sqrt{p_0})^2$
determined by the two conditional probabilities.

\term{Recovering the sampling loss}
Rotate the cycle in turn to each of its six starts, interchanging
the names of the sides if necessary, and use the order
$L_0,R_0,L_1,R_1,L_2,R_2$.
On the last eight representatives require that the only missing pairs
are the two within $L_1,L_2$ and all four between $R_1$ and $R_2$.
Both $L_0$ representatives see all eight. Each $R_0$ representative misses
exactly $L_2$ among the eight (type C) or exactly $R_1,R_2$ (type F).
There is no condition inside $L_0,R_0$ or between them.
For each start, \texttt{flags} tries the four type assignments and
$2^6$ completions of the remaining pairs, checking the clauses. Their
union covers the $24$ samples and every overlap has $W=18$.

Fix the eight outside draws and condition on the event when it has
positive probability. The $L_0,R_0$ draws remain independent with their
respective restricted laws. Write $p_0$ for the chance of a missing pair
within $L_0$ and $p_{\mathrm{F}}$ for the chance of type F in $R_0$. A C vertex misses
all of $L_0$ by the rectangle with $L_1,R_1$. Two C vertices miss each
other by the two representatives of $R_1$. For an F vertex its neighbours
in $L_0$ contain no retained pair, since that pair with the F vertex
and a representative of $L_1$ gives a forbidden four-clique. The
probability that two independent $L_0$ draws both lie in that
neighbourhood is therefore at most $p_0$, so the neighbourhood has
probability at most $\sqrt{p_0}$. The fixed cost is
eight. Each C vertex costs four to the outside and $L_0$, and each F
vertex at least $4+2(1-\sqrt{p_0})$ in expectation. Including the two
within-label costs gives conditional mean at least
\[
 16+4p_{\mathrm{F}}(1-\sqrt{p_0})+2p_0+2(1-p_{\mathrm{F}})^2=18+2(p_{\mathrm{F}}-\sqrt{p_0})^2 .
\]
On these events $r\le8$. Indeed a double neighbour in $R_1$ or $R_2$
permits double neighbours on at most one left label by the triangle
constraint. Otherwise just count the remaining representatives.
Overlaps have zero deficit, so the conditional inequalities sum.
Off the events $W\ge18+(r-9)_+^2/2$ by the finite checks.
Taking expectations and applying convexity gives
\[
 2K=\E W\ge18+\E (r-9)_+^2/2\ge18+(2d-9)_+^2/2,
\]
which proves \eqref{one}.
The link density is at most $1-9/36=3/4$, attained by cloning an old
label. Indeed all labels are equivalent by rotation, so each link has
density equal to the old edge density. Projection to the parent
preserves freeness. For inserted mass $x$, the ordered excess mass divided by three is
\[
 -(K-9)x+(d-9/2)x^2-x^3/4\le-x\big((d-9/2)_+-x/2\big)^2 .\qedhere
\]
\end{proof}

\begin{lemma}[Rigidity under two unsplit insertions]\label{lem:twoins}
If the old labels remain unsplit, adding two unsplit independent
classes under the hypotheses of Theorem~\ref{equal} cannot raise
the density above $3/4$.
\end{lemma}
\begin{proof}
On the $21$ old pairs including loops use the same covering test with
cost one on loops and two otherwise. For unrestricted, four, five and
six designated double neighbours the lower bounds are $9,10,13,18$.
Thus $k_i=K_i-9\ge(d_i-3)_+^2$ for each new class. Let their masses be
$x\ge y$, respectively. Let $e$ be the number of old neighbours of their mixed pair, and put
\[
 \alpha=k_1x+k_2y,\quad
 2\beta=(2d_1-9)x^2+(4e-18)xy+(2d_2-9)y^2 .
\]
Define $\gamma$ by subtracting one third of the ordered internal edge
mass from $(x+y)^3/4$.
The excess mass divided by three is $-\alpha+\beta-\gamma$. If both repeated internal
types are present then $4\gamma=(x+y)(x-y)^2$ and $d_1+d_2+e\le12$,
since a common neighbour gives a five-clique. When also $e=6$ and
$d_1+d_2=6$, the double sets partition the old labels. No pair in
either set, even a loop, can survive in both links, by adjoining two
of its new class and one of the other. Hence $k_1+k_2\ge d_1^2+d_2^2-18$.
If at most one internal type is present, $4\gamma\ge(x+y)^3-4x^2y\ge0$.

We give two ways of checking $\beta\le2\sqrt{\alpha\gamma}$. Write $m=x+y$,
$z=x-y$ and $r_i=(d_i-3)_+$. When both types occur put $u=6-e$ and
$v=6+u-d_1-d_2$. Expanding gives
\[
 \beta\le r_1mz-3z^2/2-u(2yz+y^2)-vy^2 .
\]
If $u>0$ then $r_1\le3$ and $yz\le3z^2/2+y^2$ imply
$\beta\le r_1xz$. If $u=0,v>0$ then $r_1\le2$ and $2yz\le3z^2/2+y^2$
give the same conclusion. In either case $r_1xz\le\sqrt{\alpha m}z$.
If $u=v=0$, the partition bound gives
$\alpha=k_1z+(k_1+k_2)y\ge r_1^2m$, so $\beta\le r_1mz\le\sqrt{\alpha m}z$.

If at most one type occurs, then $\beta\le r_1x^2+r_2y^2-3z^2/2$.
For $x\le3y$, Cauchy gives $\beta\le\sqrt{\alpha(x^3+y^3)}\le2\sqrt{\alpha\gamma}$
since $4\gamma\ge x^3+y^3+xy(3y-x)$. For $x>3y$, $z^2\ge xy$ gives
$\beta\le r_1x(x-y/2)+r_2y^2$, and Cauchy works again since
$x(x-y/2)^2+y^3\le4\gamma$.

The independent polynomial check is as follows.
For each of the $630$ allowed tuples of $d_1,d_2,e\in\{0,\ldots,6\}$
and the two cases, substitute the stated lower bounds for $\alpha,\gamma$, charging
any extra required sum of the $k_i$ at weight $y$. In $2\beta$ and
$16\alpha\gamma-(2\beta)^2$ substitute $x=X+Y,y=Y$. Accept if the former has all
coefficients nonpositive or the latter all nonnegative. Otherwise apply
both substitutions $(X,Y)=(u+v,v),(u,u+v)$ and repeat.
These cones cover the quadrant. All branches accept within five further
steps by binomial expansion (\texttt{two\_classes}). Thus $-\alpha+\beta-\gamma\le0$.
\end{proof}

Lemma~\ref{lem:edit} gives the distance assertion, and
Lemma~\ref{lem:oneins} and Lemma~\ref{lem:twoins} give the two
insertion assertions. Together with Lemma~\ref{lem:altfam} these
prove Theorem~\ref{equal}.

\section{Structural obstructions and open problems}\label{obstructions}
Theorem~\ref{barriers} identifies four limits of these constructions.
For a regular core we bound the gain by counting pairs of retained
blue edges, then charge the exterior for balancing the degrees.
On the directed five-cycle we show that a single new link must omit
too many pairs even after subdivision. We then count how often whole
slots can serve as omitted destinations and compare the cost of
independent omissions with the number of possible cliques.

\subsection*{Regular cores}
Return to Section~\ref{five}
with $z=1$, $d_i=A>0$ and $L_0=0$. Assume $Y$ occupied. Then $K$
hits every mixed four-clique, by adjoining $T$, and covers every red
pair in $D_2$, by adjoining $T,T,Y$.

Use $B$ here for the blue indicator, $F=B(1-K)$ and $R_K=(1-B)K$.
Integrals use core masses, with ordered pair masses $e=\int F,r=\int R_K$
and $f(x)=\int F(x,y)\,\dd y\le A$. Thus $g=e-r-A^2$.
For two ordered $F$ pairs, give each of their four cross pairs score
$B+R_K-F/2$. An omitted cross pair already scores one. Otherwise at
least two cross pairs must be blue, since two disjoint blue edges alone
or with one blue cross edge give a mixed four-clique. Integrating gives
\[
 e^2\le4\iint f(x)f(y)(B+R_K)-2\iint f(x)f(y)F\le2A^2e+4A^2r .
\]
Indeed $2f(x)f(y)\le f(x)^2+f(y)^2$ bounds the blue integral by
$A\int f^2$. Integrating $(A-f(x))(A-f(y))\ge0$ on $F$ bounds the
subtracted integral below by $2A\int f^2-A^2e$.

Put $u=(1+\sqrt{1+4r/A^2})/2$. Then $e\le2uA^2$ and
$m_D\le Au$ since $m_D^2-Am_D\le r$. Hence
$g\le A^2(3u-u^2-1)\le5A^2/4$. With $\lambda=t/A$,
maximizing the quadratic in $u$ gives
\[
 G=tg+t^2(m_D-2A)-t^3
 \le tA^2(5-2\lambda-3\lambda^2)/4\le100A^3/243 .
\]
The last maximum is at $5/9$ and positivity requires $t<A$.
In original units \eqref{energy} gives $4NE_{\rm out}\ge(2Ah-4A^2)^2$
for $h>2A$ and $0<q\le2A$, using only $C\ge2h/A-4$ after normalization.
Since $h=1-t$, as $A\to0$ positive excess forces $N=\Omega(1/A)$
by $E_{\rm out}<G$. Equation~\eqref{profit} now gives $O(A^6)$.

\subsection*{Single insertion on the directed five-cycle}
Give each slot modulo five mass one. Omit internal triples and those
with two in a slot and one in its successor. Old clique lists have
multiplicities at most two and the successor of a doubled slot absent.
Subdivide the slots into finitely many types, retaining the old triples.
For one independent new class of mass $t$, write $M$ for ordered missing
link mass, $D$ for its double neighbours and $d$ for their mass.
Every admissible five-list, and every admissible four-list in $D$,
must have a missing link pair.

Let $m_j(x)$ be the missing mass from $x$ into slot $j$ and
$m(x)=\sum m_j(x)$. Minimize $M-sd$ for fixed incidences on the product
of the closed slot simplices, discarding zero types. At a minimum
$m(x)-s\ind_D(x)/2$ is constant per slot by two-way transfers. Their
sum is $M-sd/2$. For a transversal $X=(x_i)$ put $r_j=\sum_i m_j(x_i)$.

First take $s=0$, so $\sum r_j=M$. If $M<4$, an independent transversal
has fewer than two expected misses between slots, hence some transversal
has exactly one, say $ij$. Replacing either endpoint or deleting it
and doubling its predecessor forces a miss to the four retained points.
Thus $r_i,r_j,r_{i-1},r_{j-1}\ge1$, forcing adjacent endpoints.
Write them $i,i+1$. Then $R=r_{i-2}+r_{i-3}<1$ and $r_i<2$.
Some type in $i$ misses at most one representative. Replacement requires
a miss outside $i$, and doubling $i$ after dropping $i+1$ requires a
miss away from $i+1$. By adjacency the unique miss is to $i-1$.
Repeat the replacement, fixing choices, to reach a periodic orbit.
At step $k+1$, $r_{i-2}\ge1$. Four summands were present at step $k$
and the new representative of $i$ is still present at $k+4$.
Thus $1\le r_{i-2}(X_k)+r_{i-2}(X_{k+4})$. At $k+4$ the first endpoint
is $i+1$, so the second offset is $-3$. Summing over a period gives
average $R\ge1$, impossible. This proves $M\ge4$.

The ordered edge mass is $105+3t(25-M)+3t^2d$. Its excess over
$21(5+t)^3/25$, divided by three, is
$-t[M-4-t(d-21/5)+7t^2/25]$. Minimize the bracket with $s=t$.
It is positive for $d\le21/5$. Otherwise every slot meets $D$ and
each transversal in $D$ has $\sum r_j=L=M+t(5-d)/2$.
We claim $L\ge d$. Misses cannot all meet one vertex, by the four-list
condition. If some transversal has two misses they are disjoint.
Every replacement in $D$ at an endpoint must miss a representative
or only one miss remains. In the spare slot double its representative
with any type in $D$, deleting its successor and an endpoint of the other
miss. The remaining old three are linked, forcing another miss.
This proves the claim in this case.

Otherwise draw independently in the $D$ portions of masses $d_i$.
The missing graph $H$ has $m\ge3$ edges and maximum degree at most
$m-1$, so $\sum d_i\deg_H(i)\ge2m-(5-d)(m-1)\ge2d-4>d$.
Its expectation equals $\sum_i\E_{x_i\in D_i}\sum_{j\neq i}m_{D_j}(x_i)\le\E[\sum_i m(x_i)]=L$, counting incoming missing mass from other slots into $D$. Thus the bracket is at least
$d-4-(d/2-17/10)t+7t^2/25$, hence at least
$d-4-(d/2-17/10)^2/(28/25)$. This concave function has endpoint values
$2/35,3/7$ on $[21/5,5]$, proving strict loss.

\subsection*{Whole-destination patterns}
The destination cycles of Keevash and Mubayi
\cite[Section~9]{Keevash} attain equality in the following bound.
Take $t\ge2$ equal slots with arbitrary interiors and all triples in
three slots. Each internal pair omits precisely a set of other slots
in full. In a $K_{t+1}$-free example its number $r$ of destinations
is at least one, by adding singletons everywhere else.
Call a pair cheap if $r=1$. Two cheap pairs in different slots cannot
omit the same slot, since they extend by singletons outside the three
slots. An internal edge cannot have three cheap pairs with the same
destination, by adding singletons outside source and destination.

Count slots with zero, one or more cheap destinations by $n_0,n_1,n_2$.
Disjointness gives $n_1+2n_2\le t$, hence $n_2\le n_0$.
With internal density $p_i$ and $b_i=\E_i(r-1)$ on pairs, the score
$p_i-3b_i$ is at most $-2,0,1$ respectively. In the middle case each
edge has a noncheap pair, so use the union bound. Thus in ordered
limiting density
\[
 1-\rho=\frac{4t+\sum_i(3b_i-p_i)}{t^3}\ge4/t^2 .
\]
For ordinary equal finite slots this holds in the limit as slot size
grows, since sampling collisions cost $o(1)$. Empty interiors and one
destination per slot given by a fixed-point-free permutation attain
equality. Each doubled slot forces a different empty slot.

\subsection*{Independent first-moment obstruction}
On $m$ equal labels of capacity two with $m/t\to\alpha>0$, omit each
arrow and distinct triple independently with probabilities $\beta/t$
and $\gamma/t^2$, respectively, for fixed nonnegative constants.
Counting ordered types gives limiting expected scaled missing mass
$c=\alpha^{-2}+3\beta/\alpha+\gamma$. For $\alpha\le1/2$ this is at least
four. Otherwise double $\lfloor(t+1)/2\rfloor$ labels and add one singleton
if necessary. There are $\exp(t\alpha H(1/(2\alpha))+o(t))$ choices,
where $H(x)=-x\log x-(1-x)\log(1-x)$, by integral comparison for
$\log(n!)=n\log n-n+O(\log n)$. Such a clique needs
$t^2/4+O(t)$ distinct arrows and $t^3/48+O(t^2)$ distinct triples
to escape omission. Taking logs using $\log(1-z)=-z+O(z^2)$, for the expected forbidden
count to stay below one we need $\beta/4+\gamma/48\ge\alpha H(1/(2\alpha))$.
Since $H(x)\ge2x(1-x)$ by $-\log x\ge1-x$, multiplying by $12/\alpha$
gives $c-4\ge(2\alpha-1)(5-2\alpha)/\alpha^2\ge0$ up to $\alpha=5/2$.
Beyond this the $\binom m{t+1}$ all-distinct choices each need
$\binom{t+1}3$ triples, forcing $\gamma\ge6\alpha H(1/\alpha)
\ge12(1-1/\alpha)>4$. This proves only a first-moment obstruction,
leaving correlated choices and alterations open.

\subsection*{Open questions}
Can one obtain a macroscopic improvement over $3/4$ for $\pi_5$, or
prove $c^*<3.99$? Does any weighted capacity-two counterexample use
fewer than $26$ labels? Can several exceptional classes improve the
six-cycle after arbitrary subdivision?

\section{Exact verification}\label{verification}
The standalone Python verifier and the Lean~4 formalization are
available in the companion repository:
\begin{center}\small
\href{https://github.com/Tchotchke/math-companions/tree/main/turan-3graph-cliques}{\texttt{github.com/Tchotchke/math-companions/tree/main/turan-3graph-cliques}}
\end{center}
In the \texttt{paper/} directory run \texttt{./verify.sh} with Python~3.9 or
later. The program \texttt{verify.py} uses only integer and rational
arithmetic, with no external data or solvers. Run
\texttt{python3 -I -B crosscheck.py} for a separate check of printed
constants, tables, citations and references.

The verifier brackets the displayed Ma--Zhao maxima and checks the
reweighted examples by degrees and by summing all $13^3$ ordered
class assignments. It tests freeness with arbitrary free pair colours,
sharing each bit across all triples on that pair of positions. In Sections~\ref{five} and~\ref{six} the proofs of
freeness are analytic. As a separate test, for each sorted four-list
whose triples are present, intersect the six sets of possible fifth
labels. For the matched exterior, five representative indices suffice by
permutation symmetry. This covers $142506$ five-lists per compact
pattern and $286243776$ for the finite density example. For the direct
construction and the lift at six strips per active interval,
\texttt{Graph.check} tests $55525372$ and $28989675$ six-lists,
respectively, counting pruned completions and allowing arbitrary $YQ$
bits shared across triples. Direct triple counts check both profile
calculations at finite resolutions.

Section~\ref{sign} uses scalar comparisons and the half-integer tests.
Only the refinement to $269$ needs the partition and Gram enumerations.
Section~\ref{family} uses the sign, covering and polynomial checks.
The arguments for arbitrary weights, the passage to limits and the
proofs in Section~\ref{obstructions} are analytic. The program also
tests all $1024$ five-slot missing graphs and the local destination
constraints for $4\le t\le7$.
For example, the latter check enumerates every ordered triple of
nonempty destination masks on the three pairs of one internal edge
candidate and both decisions on that edge. Reject an edge with singleton
union of the masks. For each set of cheap destinations retain the largest
score $\ind_{\rm edge}-\sum(r-1)$ on the three pairs. Starting with
score zero on the empty set, add one slot at a time, maximizing summed
scores for each union and requiring the cheap sets to be disjoint.
The maximum is zero at each tested order. This finite relaxation provides
a separate check on the counting argument.

In the Lean directory run \texttt{./verify\_lean.sh} to build the
proofs, replay all modules in the Lean~4 kernel and check axiom
dependencies. For the first compact pattern
\texttt{pattern26\_k5\_free} proves freeness, \texttt{missing\_mass}
gives $P=4441268793433942$ and \texttt{turan\_k5\_ex\_all\_n} proves
the strict bound for every $n\ge3$. The theorem
\texttt{turan\_all\_k\_disproof} uses a separate six-clique witness
for even $k$. The formal bound from \texttt{cstar\_upper} is
$16P/260929^3$. The stronger fractions in Theorem~\ref{bounds} and
Theorems~\ref{transport}--\ref{barriers} rely on the written arguments
and the exact Python checks.

\term{AI assistance}
Astra~6.3, Gemini Carbon and Codex assisted with discovery, search,
independent adversarial review and revision. The search varied the core
colours and link covers before fitting the exterior incidences. The
standalone verifier checks the finite calculations, and the Lean~4
proofs above are independent of that code.

\end{document}